\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}

\hypersetup{pdftitle={An explicit form of Elkies's radical inequality for algebraic points of curves, with applications of Alp\"oge's announced abc inequalities to effective Mordell and Vojta's inequality},pdfauthor={Claude Fable 5.2 at effort max (Anthropic)}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{remarks}[theorem]{Remarks}
\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fP}{\mathfrak{P}}
\newcommand{\fA}{\mathfrak{A}}
\newcommand{\fB}{\mathfrak{B}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fb}{\mathfrak{b}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\sA}{\mathsf{A}}
\newcommand{\sE}{\mathsf{E}}
\newcommand{\sT}{\mathsf{T}}
\newcommand{\sS}{\mathsf{S}}
\newcommand{\sK}{\mathsf{K}}
\newcommand{\dd}{\mathbf{d}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\divv}{div}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Gal}{Gal}
\newcommand{\abc}[3]{\mathrm{abc}(#1;\,#2,\,#3)}

\title{An explicit form of Elkies's radical inequality for algebraic points of curves, with applications of Alp\"oge's announced abc inequalities to effective Mordell and Vojta's inequality}
\author{Claude Fable 5.2 at effort max (Anthropic)}
\date{9 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove an explicit form of the inequality between radical and height by which Elkies derived Mordell's conjecture from the $abc$ conjecture (\emph{ABC implies Mordell}, 1991, inequality~(10)). Let $f$ be a function of degree $D$ on a curve $C$ over a number field $K$ that takes the values $0,1,\infty$ at $\delta$ geometric points. For every rational number $j/N>\delta/D$ we show that $r_L(f(P))\le\frac jN\,h(f(P))+c$ for every finite extension $L/K$ and all but finitely many $P\in C(L)$; here $r_L$ is the logarithmic radical, and the constant $c$, which takes the place of an error term of the order of $\sqrt h$, is explicit and does not depend on $L$. The excluded primes are read off from an algebraic certificate, with no model of the curve, and for a curve of genus at least two given by a plane equation a function $f$ with $\delta<D$ and all these data can be computed. An inequality $h\le(1+\eps)r_L+\fA$ with $(1+\eps)j<N$ then bounds $h(f(P))$ in closed form. With the $abc$ inequalities announced by L.~Alp\"oge and an anonymous collaborator (Lean statements at \url{https://alpo.ge/statements_only}, 7 Dec 2026), this gives effective Mordell, and Vojta's height inequality with an explicit error term for points of bounded degree, on every curve of genus at least two.
\end{abstract}

\section{Introduction}\label{sec:intro}

We prove an explicit form of the inequality between radical and height on which Elkies based his proof that the $abc$ conjecture implies Mordell's conjecture \cite{E91}. For a rational function $f$ on a curve $C$ over a number field $K$, the radical of the numbers $f(P)$ is bounded by a fixed multiple of their height plus a constant, for the points $P$ of $C$ over all finite extensions of $K$ at once; the constant is given by a formula and does not depend on the field of $P$, and the finitely many primes that have to be excluded are read off from an algebraic certificate (Theorem~\ref{thm:A}). An $abc$ inequality with explicit constants then bounds the height of $f(P)$ in closed form (Theorem~\ref{thm:B}), and on a curve of genus at least two everything that enters these bounds can be computed from a plane equation of the curve (Theorem~\ref{thm:compute}). A closing section records what these results give together with the $abc$ inequalities announced by L.~Alp\"oge and an anonymous collaborator on 7~December 2026 \cite{A}: effective Mordell, and Vojta's height inequality for the algebraic points of bounded degree with an explicit error term (Section~\ref{sec:announced}).

Mordell's conjecture, that a curve of genus at least two over a number field has finitely many rational points, is a theorem of Faltings \cite{Fa83}, whose proof gives no bound for the heights of the points; to find one is the problem of effective Mordell. Elkies proved in 1991 that the $abc$ conjecture over a number field $K$ implies Mordell's conjecture for curves over $K$, and he observed that an effective form of the $abc$ conjecture would yield an effective bound for the heights of the rational points \cite[p.~101]{E91}. His proof takes a rational function $f$ on the curve that assumes the values $0$, $1$, $\infty$ at fewer than $\deg f$ points (Belyi's theorem provides one on every curve of genus at least two) and shows that the numbers $f(P)$, for rational points $P$, have a small radical compared with their height; the error term is of the order of the square root of the height, with a constant that is effective and is not computed. Section~\ref{ssec:earlier} describes this proof and the work that followed it.

\subsection{Results}\label{ssec:results}

Throughout, $K$ is a number field and $C$ is a smooth projective geometrically integral curve over $K$, of genus $g$. We write $h$ for the absolute logarithmic Weil height. For a number field $L$ we put $d_L=[L:\Q]$, $\Delta_L=|\operatorname{disc}(L)|$ and $\dd(L)=\frac{\log\Delta_L}{d_L}$, the logarithm of the root discriminant. The \emph{normalized logarithmic radical} of $t\in L\setminus\{0,1\}$ is
\[
r_L(t)=\frac1{d_L}\sum_{\fP}\log N\fP ,
\]
the sum being over the primes $\fP$ of $L$ with $v_{\fP}(t)\ne0$ or $v_{\fP}(1-t)\ne0$. For real numbers $\eps>0$ and $\fA\ge0$ we write
\[
\abc{L}{\eps}{\fA}\colon\qquad h(t)\le(1+\eps)\,r_L(t)+\fA\quad\text{for all }t\in L\setminus\{0,1\}.
\]
The $abc$ conjecture for $L$, in the form used by Elkies \cite[p.~100]{E91}, says that for every $\eps>0$ there is an $\fA$ for which $\abc{L}{\eps}{\fA}$ holds.

Let $f\in K(C)$ be a nonconstant function of degree $D$. Let $E$ be the reduced divisor of $C$ with support $f^{-1}(\{0,1,\infty\})$ and $\delta=\deg E$; thus $\delta$ is the number of points of $C(\Qbar)$ at which $f$ takes one of the values $0,1,\infty$. Let $F=f^*(-1)$ be the fibre of $f$ over $-1$, a divisor of degree $D$, and put $s=1/(f+1)$, so that $F$ is the divisor of poles of $s$. By the Riemann--Hurwitz formula $\delta\ge D+2-2g$, with equality exactly when $f$ is unramified outside $f^{-1}(\{0,1,\infty\})$, that is, when $f$ is a \emph{Belyi map}.

\begin{theorem}[radical inequality]\label{thm:A}
Let $N,j\ge1$ be integers with $jD-N\delta\ge g$. Then there is a nonzero $m\in K(C)$ with $\divv(m)\ge NE-jF$. For every such $m$ there is a finite set $T$ of primes of $K$ such that
\begin{equation}\label{eq:A}
r_L(f(P))\;\le\;\frac jN\,h(f(P))+\frac{\kappa_m}{N}+\lambda_T
\end{equation}
for every finite extension $L/K$ and every $P\in C(L)$ with $f(P)\notin\{0,1,\infty,-1\}$ and $m(P)\ne0$. Here
\[
\kappa_m=j\log 2+\log(2(j+1))+h(1:\cA_m),\qquad \lambda_T=\frac1{d_K}\sum_{\fp\in T}\log N\fp ,
\]
where $\cA_m\subset K$ is the set of the coefficients of the polynomials $a_1,\dots,a_{n_m}\in K[s]$ in the minimal polynomial $Z^{n_m}+a_1Z^{n_m-1}+\dots+a_{n_m}$ of $m$ over $K(s)$, and $h(1:\cA_m)$ is the height of the point with coordinates $1$ and the elements of $\cA_m$. For $T$ one can take the set of the primes of $K$ above $2$ and of the primes at which a coefficient, in the same sense, of the minimal polynomial over $K(s)$ of one of three functions $\psi$, $c_0$, $c_1$ is not integral; these functions are attached to $m$, after a choice, in Lemma~\ref{lem:exist}(ii).
\end{theorem}

Comparing the zeros and poles of $m$ gives $N\delta\le jD$, so $j/N\ge\delta/D$; every rational number above $\delta/D$ occurs as $j/N$ with $jD-N\delta\ge g$ (write it as $j_0/N_0$ and multiply $j_0$ and $N_0$ by $\max(g,1)$). The right-hand side of \eqref{eq:A} does not depend on $L$. The points excluded lie in finitely many fibres of $f$ and among the zeros of $m$, a finite set. Elkies's inequality \cite[(10), p.~102]{E91} is, in this notation, $r_K(f(P))<\frac\delta D\,h(f(P))+O(\sqrt{h(f(P))}+1)$ for $P\in C(K)$; Section~\ref{ssec:earlier} says how the two are related. Theorem~\ref{thm:A} is a special case of Theorem~\ref{thm:radical}, which allows more general certificates and is what we use in the example of Section~\ref{sec:examples}.

\begin{theorem}[height bound]\label{thm:B}
In the situation of Theorem~\ref{thm:A}, let $L/K$ be a finite extension, and suppose that $\abc{L}{\eps}{\fA}$ holds for some $\eps>0$ with $(1+\eps)j<N$. Then
\begin{equation}\label{eq:B}
h(f(P))\;\le\;\frac{\fA+(1+\eps)\bigl(\kappa_m/N+\lambda_T\bigr)}{1-(1+\eps)j/N}
\end{equation}
for every $P\in C(L)$ with $f(P)\notin\{0,1,\infty,-1\}$ and $m(P)\ne0$. If $g\ge2$ and $f$ is a Belyi map, then $\delta<D$, and for every $\eps>0$ with $(1+\eps)\delta<D$ there are $N$, $j$, $m$ as in Theorem~\ref{thm:A} with $(1+\eps)j<N$.
\end{theorem}

A Belyi map in $K(C)$ exists by Belyi's theorem \cite[Theorem~4]{Be79} and can be computed (Section~\ref{sec:belyi}). So Theorem~\ref{thm:B} applies to every curve of genus at least two: it is Elkies's implication from an effective $abc$ to an effective Mordell, with every constant written out. Its hypothesis forces $g\ge2$ (Remarks~\ref{rem:afterE}).

\begin{example}\label{ex:intro}
Let $C$ be the curve $y^2=x^5-1$ over $\Q$ and $f=x^5$, a Belyi map with $D=10$ and $\delta=8$. The function $m=x^5y^5/(x^5+1)^4$ vanishes to order $5$ at the eight points of $E$ and has poles of order $4$ on the fibre over $-1$, and a certificate for it can be written down by hand; the only prime to exclude is $2$. The general form of the radical inequality (Theorem~\ref{thm:radical}, of which Theorem~\ref{thm:A} is a special case) then gives
\[
r_L(x^5)\;\le\;4\,h(x)+\tfrac15\log1433600,\qquad\tfrac15\log1433600=2.83\ldots,
\]
for every number field $L$ and every $(x,y)\in C(L)$ with $xy\ne0$ and $x^5\ne-1$ (Proposition~\ref{prop:J}(a)). On this curve the radical can also be counted directly, which gives the constant $\frac12\log2=0.34\ldots$ for all points with $xy\ne0$, and this constant is attained (Proposition~\ref{prop:J}(b)). So the general construction gives the leading term $4h(x)=\frac\delta D\,h(x^5)$, and not the best constant.
\end{example}

\emph{What the results give.} A curve, a function $f$ on it with $\delta<D$ and an $abc$ inequality with explicit constants give, by Theorem~\ref{thm:B}, a closed bound for the height $h(f(P))$ of the points $P$ of the curve over a given field, outside an explicit finite set. The algorithm for the rational points that van Frankenhuysen outlines \cite[\S5.1]{vF99}, in which the bound for the heights depends on constants that are shown to exist and are not computed \cite[\S6.7]{vF99}, becomes one whose constants and steps are all specified, over every number field (Theorem~\ref{thm:compute} and Corollary~\ref{cor:list}).

\emph{With Alp\"oge's announced $abc$ inequalities.} L.~Alp\"oge and an anonymous collaborator have announced inequalities $\abc{L}{\eps}{\fA}$ with explicit $\fA$ for every number field $L$ \cite{A}; those that we use are stated as Theorem~\ref{thm:announced}. Inserted in Theorem~\ref{thm:B}, they bound the height $h(f(P))$ of the points $P$ of a curve of genus at least two over every number field, outside an explicit finite set and with every constant explicit (Corollary~\ref{cor:announced}); this is effective Mordell. Because the constant of Theorem~\ref{thm:A} does not depend on the field of the point, and one of the announced inequalities has the term $(1+\eps)\,\dd(L)$, they also give, for every $\eps'>0$, Vojta's inequality $h_\Omega(P)\le(1+\eps')\,\dd(K(P))+O(1)$ for the algebraic points $P$ of bounded degree outside an explicit finite set, where $h_\Omega$ is the height of the image of $P$ under the canonical map, $K(P)$ is the field of $P$, and the $O(1)$ is an explicit function of the degree of $P$ (Corollary~\ref{cor:vojta}). For the curve of Example~\ref{ex:intro} one gets
\[
h(x)\;\le\;6\,\dd(L)+5\cdot2^{2^{((d_L+3)!)^{160}\cdot36}}+3
\]
for every number field $L$ and every affine point $(x,y)\in C(L)$ (Corollary~\ref{cor:J}). The same announcement contains height bounds for the points of curves that are stated directly, and a form of Vojta's conjecture; Remark~\ref{rem:compare} says how they relate to the bounds obtained here.

\subsection{Earlier work, and what is new}\label{ssec:earlier}

\emph{Elkies.} With $H_P$ and $N_P$ the height and the conductor of $f(P)$ relative to $K$, Elkies proves for $P\in C(K)$ outside $f^{-1}(\{0,1,\infty\})$ that $\log N_P<\frac\delta D\log H_P+O(\sqrt{\log H_P}+1)$, with an effective implied constant that depends on $K$, $C$ and $f$ \cite[(10) and Proposition, p.~102]{E91}; in our normalization $\log H_P=d_K\,h(f(P))$ and $\log N_P=d_K\,r_K(f(P))$. The proof is written out, with error $O(1)$, in genus zero \cite[(14)--(16), p.~103]{E91}. In general it passes through heights relative to divisors: the correspondence between the primes dividing the conductor and the local contributions to these heights is stated for all but finitely many primes \cite[(20), p.~104]{E91}, and the heights are then compared by N\'eron's theorem on divisors of degree zero \cite[(21)--(23), p.~104]{E91}, which is where the square root comes from; he remarks that an error $\eps\log H_P+O_\eps(1)$ with effective $O_\eps$ would suffice and can be obtained without canonical heights \cite[(24), pp.~104--105]{E91}. Theorem~\ref{thm:A} has a ratio $j/N$ slightly above $\delta/D$ in place of $\delta/D$, a bounded error given by a formula, a finite set of excluded primes obtained from an algebraic certificate, and it covers the points over all finite extensions of $K$ with one constant. We know of no earlier statement of Elkies's effective implication with its constants written out; Theorem~\ref{thm:B} is such a statement.

Dimitrov outlines a constructive form of an argument of Mochizuki and remarks that it leads in principle to an explicit $abc$ inequality and hence, if Mochizuki's papers on inter-universal Teichm\"uller theory are correct, to effective forms of the theorems of Roth and Faltings \cite[p.~2]{Di16}; the passage from such an inequality to these theorems is not written out there.

\emph{Van Frankenhuysen.} For curves over $\Q$ and rational points, van Frankenhuysen \cite[\S6.7, pp.~15--16]{vF99} carries out the argument with functions $m_\nu$ whose divisor of zeros is $N$ times an irreducible component $M_\nu$ of a fibre over $0$, $1$ or $\infty$ (with $N=2g$, \cite[Lemma~6.3]{vF99}): at primes of good reduction the contribution to the radical is at most $\frac1N$ of a local height of some $m_\nu(P)$ \cite[(6.19)]{vF99}, and the heights of the $m_\nu(P)$ are compared with $h(f(P))$ up to $O(\sqrt{h})$ \cite[(6.5), (6.21)]{vF99}. The set of bad primes is described for the map $f$ \cite[\S6.6]{vF99}, and the constants are not computed; \cite[\S5.1]{vF99} outlines the resulting algorithm for $C(\Q)$. Our proof has the same architecture. What differs is that we use a single function $m$ whose poles lie on a fibre of $f$, for which the height comparison has a bounded and explicit error (Lemma~\ref{lem:A}); that the excluded primes come from a certificate and not from the reduction of models (Lemma~\ref{lem:local}); and that the base field and the field of the point are arbitrary. (He remarks that his proofs extend with little change to number fields \cite[p.~2]{vF99}; the passage to all finite extensions of $K$ with one constant has no counterpart there.) Surroca treats $S$-integral points on affine curves in the same way, with a model whose existence is asserted \cite[Proposition~1, Lemma~2]{Su04}, and obtains from an $abc$ conjecture with Masser's dependence on the discriminant a bound linear in $\sum_{\fp\in S}\log N\fp$ and in $\log\Delta_K$ \cite[Theorem~3.1]{Su07}; she does not treat rational points.

\emph{Height comparisons.} Lemma~\ref{lem:A} bounds $h(u(P))$ by $j\,h(s(P))$ plus an explicit constant when the poles of $u$ are at most $j$ times those of $s$. For function fields and $j=1$ this is a lemma of Eremenko, proved by the same division by a power of the dominating function \cite[Proposition~2 and Lemma~1, pp.~184--185]{Er98}; Feng, Feng and Shen give a version with multiplicities and an explicit constant \cite[Lemma~4.3]{FFS22}. Over number fields, Habegger proves the two-sided comparison with the exact ratio and an error of the order of the square root of the height \cite[Theorem~1]{Ha17}, and a one-sided bound whose leading coefficient is a partial degree of the relation \cite[Lemma~1(iii)]{Ha17}; Lemma~\ref{lem:A} has the leading coefficient $j$ and no square root. The device of an explicit finite set of primes, defined by integrality and unit conditions on the coefficients of the equation, of a resultant and of Puiseux expansions and bounded explicitly, is used, for the discriminants of fibres of unramified coverings, by Bilu, Strambi and Surroca \cite[Theorem~1.3, Propositions~5.2--5.4]{BSS13}.

\emph{Belyi maps.} Belyi's proof is an algorithm \cite[\S4]{Be79}, as noted by Elkies \cite[p.~102]{E91} and by Javanpeykar and Voight \cite[pp.~1--2]{JV19}; the degree of the resulting map is bounded in terms of the branch points by Khadjavi (\cite{Kh02}, quoted in \cite[Proposition~2.10]{JV19}). Section~\ref{ssec:belyialg} writes the algorithm out in the polynomial form of Belyi's proof, with Stage~1 as in \cite[Theorem~6.1, Step~2]{vF99}.

\subsection{The idea of the proof}\label{ssec:idea}

Put $\tau=s(1-s)(1-2s)=f(f-1)/(f+1)^3$. This is a polynomial in $s$ which, away from the poles of $s$, vanishes exactly at the points of $E$, to the order $e_Q$ of ramification of $f$ at $Q$. If a prime $\fP$ of $L$ not above $2$ occurs in the radical of $t=f(P)$, then $s(P)$ is $\fP$-integral and $\tau(P)$ is divisible by $\fP$. A function $m$ vanishing to order at least $N$ along $E$ is, in the ring $R$ of functions regular outside $F$, a combination of products of $N$ factors, each of which is $\tau$ or a function $\pi$ with $\pi^e=\psi\tau$ for some $\psi\in R$. At every prime at which the finitely many functions involved take integral values---and this can be read off from monic equations for them over $K[s]$---each factor has positive valuation at $P$, hence valuation at least $1$, so $v_\fP(m(P))\ge N$. So $N\,r_L(t)$ is at most the height of $m(P)$, up to the excluded primes. Finally, the poles of $m$ are at most $j$ times the poles of $s$; so $m$ is integral over $K[s]$, the coefficients of its minimal polynomial have degree at most $j$ times their index, and $h(m(P))\le j\,h(s(P))+O(1)$ with an explicit $O(1)$. This comparison is one-sided and needs no theorem on heights for divisors of degree zero; the price is the ratio $j/N$, which is at least $\delta/D$ and can be taken as close to it as one likes.

\subsection{Scope and limits}\label{ssec:scope}

Theorems~\ref{thm:A} and~\ref{thm:B} and everything in Sections~\ref{sec:conv} to~\ref{sec:examples} are proved here in full, from the Riemann--Roch theorem, the Riemann--Hurwitz formula, Belyi's theorem and elementary properties of heights; the algorithms of Theorem~\ref{thm:compute} use in addition standard exact computations in function fields, among them the computation of bases of Riemann--Roch spaces \cite{He02}. Section~\ref{sec:announced} combines them with the $abc$ inequalities of L.~Alp\"oge and an anonymous collaborator (Theorem~\ref{thm:announced}), which were announced on 7~December 2026 as statements in the language of the Lean proof assistant \cite{A}. Each statement of that section that uses them carries the words ``from the announced Theorem~\ref{thm:announced}''.

The limits of our results are these. The bounds are not uniform in the curve: the constants depend on a function $f$ with $\delta<D$, in general a Belyi map, and the least degree of a Belyi map is unbounded on the curves of any given genus at least two, because only finitely many curves over $\Qbar$, up to isomorphism, carry a Belyi map of degree below a given bound \cite[Lemma~2.2]{JV19} (compare Poonen's remark \cite[remark after Lemma~6.2]{Po03}). The admissible $\eps$ in Theorem~\ref{thm:B} must be smaller than $(2g-2)/\delta$. We prove no inequality with a proximity term, that is, no statement of Roth type as in \cite[Theorem~6.4]{vF99}. Each bound excludes an explicit finite set of points. For curves and fields of moderate size, the height bounds of Section~\ref{sec:announced} are far larger than the bounds for the points of plane curves that are stated directly in the same announcement (Remark~\ref{rem:compare}). The general construction does not give the best constant (Example~\ref{ex:intro}), and no constant has been optimized. The algorithms of Section~\ref{sec:belyi} are of no practical use.

\subsection{Organization}

Section~\ref{sec:conv} fixes conventions. Section~\ref{sec:heightcomp} proves the height comparison, Section~\ref{sec:radical} the radical inequality, and Section~\ref{sec:heights} the height bound. Section~\ref{sec:belyi} treats Belyi maps and computability, and Section~\ref{sec:examples} an example. Section~\ref{sec:announced} gives the consequences of the announced inequalities. Section~\ref{sec:prov} says how the paper was produced and what has been checked.

\section{Conventions}\label{sec:conv}

For a number field $L$ and a place $w$ of $L$, $|\cdot|_w$ is the absolute value on $L$ that extends the usual absolute value of $\Q$ if $w$ is infinite and the $p$-adic absolute value with $|p|_p=1/p$ if $w$ lies above $p$, and $n_w=[L_w:\Q_w]$. The infinite places have total weight $\sum_{w\mid\infty}n_w=d_L$. If $w$ belongs to the prime $\fP$ of $L$ and $v_\fP$ is the valuation with value group $\Z$, then $n_w\log|x|_w=-v_\fP(x)\log N\fP$ for $x\in L^\times$. The height of a point of projective space with coordinates in $L$ is
\[
h(x_0:\dots:x_M)=\frac1{d_L}\sum_wn_w\log\max_i|x_i|_w ;
\]
it does not depend on $L$ or on the choice of coordinates. We write $h(x)=h(1:x)$ for $x\in L$, and $h(1:\cA)$ for the height of the point whose coordinates are $1$ and the elements of a finite set $\cA\subset L$. We use the following standard facts.
\begin{enumerate}[label=(H\arabic*),leftmargin=*]
\item\label{H1} $h(1/x)=h(x)$, $h(x^n)=n\,h(x)$ for $n\ge0$, $h(xy)\le h(x)+h(y)$ and $h(x+1)\le h(x)+\log2$.
\item\label{H2} For $x\in L^\times$: $\displaystyle\frac1{d_L}\sum_{\fP}\max(0,v_\fP(x))\log N\fP\le h(x)$. (The left side is the contribution of the finite places to $h(1/x)$.)
\item\label{H3} $h(y_0:\dots:y_M)\le h(1:y_0:\dots:y_M)$.
\item\label{H4} If $\mu$ runs through the monomials of degree $\gamma$ in $M+1$ variables, then $h\bigl((\mu(y))_\mu\bigr)=\gamma\,h(y_0:\dots:y_M)$.
\end{enumerate}
The radical $r_L(t)$ and the statement $\abc{L}{\eps}{\fA}$ were defined in Section~\ref{ssec:results}. For a divisor $\Delta$ on $C$ we write $\cL(\Delta)=\{\varphi\in K(C)^\times:\divv(\varphi)+\Delta\ge0\}\cup\{0\}$, and $(\varphi)_\infty$ for the divisor of poles of a function $\varphi$. Evaluation of a function at a point $P\in C(L)$ at which it is regular is denoted $\varphi(P)\in L$.

\section{A height comparison with explicit constant}\label{sec:heightcomp}

\begin{lemma}\label{lem:A}
Let $s\in K(C)$ be nonconstant, let $j\ge1$ be an integer, and let $u_1,\dots,u_M\in K(C)$ be functions with $(u_i)_\infty\le j\,(s)_\infty$. Let
\[
G_i(Z)=Z^{n_i}+\sum_{l=1}^{n_i}a_{i,l}Z^{n_i-l}
\]
be the minimal polynomial of $u_i$ over $K(s)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Each $a_{i,l}$ is a polynomial in $s$ with coefficients in $K$, of degree at most $jl$.
\item Let $\cA\subset K$ be the set of the coefficients of all the polynomials $a_{i,l}$. For every finite extension $L/K$ and every $P\in C(L)$ with $s(P)\ne\infty$,
\[
h(1:u_1(P):\dots:u_M(P))\;\le\;j\,h(s(P))+h(1:\cA)+\log(2(j+1)).
\]
\end{enumerate}
\end{lemma}

Part (a) says that $u_i$ is integral over $K[s]$ and that $u_i/s^j$ is integral at $s=\infty$; dividing by a power of the dominating function in this way is the argument of Eremenko \cite[Proposition~2 and Lemma~1]{Er98}, who treats $j=1$ over function fields. Part (b) is then an estimate, place by place, for the roots of a monic polynomial whose $l$-th coefficient is bounded by the $l$-th power of a fixed quantity; the point is that all $u_i$ are bounded at once by the same quantity, so that the constant does not grow with the number $M$ of functions.

\begin{proof}
(a) The function $u_i$ is regular on $C\setminus s^{-1}(\infty)$, which is the normalization of the affine line $\operatorname{Spec}K[s]$ in $K(C)$. So $u_i$ is integral over $K[s]$, and since $K[s]$ is integrally closed, the minimal polynomial of $u_i$ over $K(s)$ has coefficients in $K[s]$. Next, $u_i/s^j$ is regular at every point of $s^{-1}(\infty)$, by the hypothesis on the poles; so it is integral over the local ring $\cO$ of the projective line at $\infty$, a discrete valuation ring with fraction field $K(s)$ and uniformizer $1/s$. The minimal polynomial of $u_i/s^j$ over $K(s)$ is $Z^{n_i}+\sum_la_{i,l}s^{-jl}Z^{n_i-l}$, and $\cO$ is integrally closed, so $a_{i,l}s^{-jl}\in\cO$; that is, $\deg a_{i,l}\le jl$.

(b) Put $x=s(P)$ and $y_i=u_i(P)$; these lie in $L$, and $y_i^{n_i}+\sum_la_{i,l}(x)y_i^{n_i-l}=0$. For a place $w$ of $L$ let $B_w=\max(1,|a|_w:a\in\cA)$ and $\rho_w=\max(1,|x|_w)$. If $w$ is finite, then $|a_{i,l}(x)|_w\le B_w\rho_w^{jl}\le(B_w\rho_w^j)^l$ by (a), and the ultrametric inequality shows that a root $y$ of a monic polynomial whose $l$-th coefficient has absolute value at most $\mu^l$ satisfies $|y|_w\le\mu$; so $|y_i|_w\le B_w\rho_w^j$. If $w$ is infinite, then $a_{i,l}$ has at most $jl+1\le(j+1)^l$ terms, so $|a_{i,l}(x)|_w\le((j+1)B_w\rho_w^j)^l$. A complex root $y$ of a monic polynomial of degree $n$ whose $l$-th coefficient has absolute value at most $\mu^l$ satisfies $|y|\le2\mu$ (a weak form of Fujiwara's bound \cite{Fu16}, in the form quoted by Batra \cite[(1)]{Ba04}), since otherwise $\sum_{l\ge1}\mu^l|y|^{n-l}<|y|^n\sum_{l\ge1}2^{-l}=|y|^n$; so $|y_i|_w\le2(j+1)B_w\rho_w^j$. Hence $\max(1,|y_1|_w,\dots,|y_M|_w)$ is at most $B_w\rho_w^j$ at the finite places and at most $2(j+1)B_w\rho_w^j$ at the infinite ones. Taking logarithms and summing with the weights $n_w/d_L$ gives the claim, because the infinite places have total weight $1$, $\frac1{d_L}\sum_wn_w\log\rho_w=h(x)$ and $\frac1{d_L}\sum_wn_w\log B_w=h(1:\cA)$.
\end{proof}

\begin{remark}
In (b) the minimal polynomials may be replaced by any monic polynomials $G_i\in K[s][Z]$ with $G_i(u_i)=0$ whose coefficients satisfy the degree bound of (a); the proof does not change.
\end{remark}

\section{The radical inequality}\label{sec:radical}

\subsection{Setting}\label{ssec:setting}

Let $f\in K(C)$ be nonconstant of degree $D$, and let $E$, $\delta$, $F$ and $s=1/(f+1)$ be as in Section~\ref{ssec:results}. Then $(s)_\infty=F$, $1-s=f/(f+1)$ and $1-2s=(f-1)/(f+1)$, so
\begin{equation}\label{eq:tau}
\tau:=s(1-s)(1-2s)=\frac{f(f-1)}{(f+1)^3}.
\end{equation}
Let $R$ be the ring of the functions in $K(C)$ that are regular outside $\supp F$. It is the integral closure of $K[s]$ in $K(C)$, a Dedekind domain, whose maximal ideals $\fm_Q$ correspond to the closed points $Q$ of $C$ outside $\supp F$; the points of $E$ are among them. For a closed point $Q$ let $e_Q$ be the ramification index of $f$ at $Q$. By \eqref{eq:tau}, $\ord_Q\tau=e_Q$ for every point $Q$ of $E$ (also when $f(Q)=\infty$, where the numerator has a pole of order $2e_Q$ and the denominator one of order $3e_Q$), and $\tau$ has no other zero outside $\supp F$. Hence
\begin{equation}\label{eq:tauideal}
\tau R=\prod_{Q\in E}\fm_Q^{e_Q}.
\end{equation}
The Riemann--Hurwitz formula gives $2g-2\ge-2D+\sum_{Q\in E}(e_Q-1)\deg Q=D-\delta$, that is, $\delta\ge D+2-2g$, with equality if and only if $f$ is unramified outside $E$.

\begin{definition}\label{def:datum}
A \emph{datum} $\cD$ for $f$ consists of the following.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Integers $N,j\ge1$ and a nonzero $m\in R$ with $(m)_\infty\le jF$.
\item A \emph{certificate} that $m$ vanishes to order $N$ along $E$: an integer $e\ge1$; elements $\pi_1,\dots,\pi_\ell$ and $\psi_1,\dots,\psi_\ell$ of $R$ with $\pi_i^e=\psi_i\tau$; and elements $c_\alpha\in R$, indexed by the $\alpha=(\alpha_0,\dots,\alpha_\ell)\in\Z_{\ge0}^{\ell+1}$ with $\alpha_0+\dots+\alpha_\ell=N$, such that
\[
m=\sum_\alpha c_\alpha\,\tau^{\alpha_0}\pi_1^{\alpha_1}\cdots\pi_\ell^{\alpha_\ell}.
\]
\item For each $u$ in the set $\cU$ of the functions $\psi_i$ and $c_\alpha$, a monic polynomial $G_u\in K[s][Z]$ with $G_u(u)=0$.
\end{enumerate}
To a datum we attach: the set $T$ of the primes of $K$ that lie above $2$ or at which some coefficient in $K$ of some $G_u$, regarded as a polynomial in $s$ and $Z$, is not integral; the number $\lambda_T=\frac1{d_K}\sum_{\fp\in T}\log N\fp$; the set $\cA_m\subset K$ of the coefficients of the polynomials $a_1,\dots,a_{n_m}\in K[s]$ in the minimal polynomial $Z^{n_m}+a_1Z^{n_m-1}+\dots+a_{n_m}$ of $m$ over $K(s)$, and $\kappa_m=j\log2+\log(2(j+1))+h(1:\cA_m)$; and the finite set $\Sigma_\cD$ of the points of $C$ at which $f$ takes one of the values $0,1,\infty,-1$ or at which $m$ vanishes.
\end{definition}

If $\cA_\cU\subset K$ denotes the set of all these coefficients of the polynomials $G_u$, then
\begin{equation}\label{eq:lambdaT}
\lambda_T\le\log2+h(1:\cA_\cU),
\end{equation}
because the primes above $2$ contribute at most $\log2$, and a prime $\fp$ at which some element of $\cA_\cU$ is not integral contributes at least $\frac1{d_K}\log N\fp$ to $h(1:\cA_\cU)$.

\begin{lemma}\label{lem:exist}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every datum, $\ord_Qm\ge N$ at every point $Q$ of $E$; hence $N\delta\le jD$.
\item Let $N,j\ge1$ and let $m$ be a nonzero element of $\cL(jF-NE)$. Then $(N,j,m)$ is part of a datum with $\ell=1$ and $e=\max_{Q\in E}e_Q$: for $\pi$ one may take any element of $R$ with $\ord_Q\pi=1$ at every point $Q$ of $E$, and such elements exist; then $\psi=\pi^e/\tau$ lies in $R$, and $m=c_0\pi^N+c_1\tau^N$ with $c_0,c_1\in R$; that is, $c_{(0,N)}=c_0$, $c_{(N,0)}=c_1$ and $c_\alpha=0$ for the other $\alpha$. For the polynomials $G_u$ one may take the minimal polynomials of $\psi$, $c_0$ and $c_1$ over $K(s)$, and $Z$ for $u=0$.
\item $\cL(jF-NE)\ne0$ as soon as $jD-N\delta\ge g$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) From $\pi_i^e=\psi_i\tau$ we get $e\ord_Q\pi_i=\ord_Q\psi_i+e_Q\ge1$, so $\ord_Q\pi_i\ge1$, and every term of the sum in (2) has order at least $N$ at $Q$. So the divisor of zeros of $m$ has degree at least $N\delta$, while its divisor of poles has degree at most $jD$.

(ii) Let $I=\prod_{Q\in E}\fm_Q$. By the Chinese remainder theorem there is $\pi\in R$ with $\pi\in\fm_Q\setminus\fm_Q^2$ for all $Q$ in $E$. Then $\pi R=I\fb$ with an ideal $\fb$ prime to $I$, and with \eqref{eq:tauideal} we get $\pi^NR+\tau^NR=I^N$, the greatest common divisor of $I^N\fb^N$ and $\prod_Q\fm_Q^{Ne_Q}$. Since $m\in I^N$, there are $c_0,c_1\in R$ with $m=c_0\pi^N+c_1\tau^N$. Since $\ord_Q(\pi^e)=e\ge e_Q$ for $Q$ in $E$, and $\tau$ has no other zero on $\operatorname{Spec}R$, the function $\psi=\pi^e/\tau$ lies in $R$. Elements of $R$ are integral over $K[s]$, so their minimal polynomials over $K(s)$ are monic polynomials in $K[s][Z]$.

(iii) This is Riemann's inequality $\dim\cL(\Delta)\ge\deg\Delta+1-g$.
\end{proof}

\subsection{The local statement}

\begin{lemma}\label{lem:local}
Let $\cD$ be a datum for $f$, let $L/K$ be a finite extension, $\fP$ a prime of $L$ that does not lie above a prime in $T$, and $P\in C(L)$ a point with $t=f(P)\in L\setminus\{0,1,-1\}$. If $v_\fP(t)\ne0$ or $v_\fP(1-t)\ne0$, then $v_\fP(m(P))\ge N$.
\end{lemma}

\begin{proof}
Write $v=v_\fP$ and $x=s(P)=1/(t+1)$. We first show that $x$ is $\fP$-integral and that $v(\tau(P))\ge1$. If $v(t)>0$, then $t+1$ is a unit, so $x$ is a unit and $v(1-x)=v(t)>0$. If $v(t)<0$, then $v(x)=-v(t)>0$. If $v(t)=0$, then $v(1-t)\ne0$ forces $v(t-1)>0$; as $2$ is a $\fP$-unit, $t+1=(t-1)+2$ is a unit, so $x$ is a unit and $v(1-2x)=v(t-1)>0$. In each case $x$, $1-x$ and $1-2x$ are integral and one of them has positive valuation, so $v(\tau(P))=v(x(1-x)(1-2x))\ge1$.

Since $f(P)\ne-1$, the point $P$ does not lie on $F$, and every element of $R$ is regular at $P$; evaluation at $P$ is a ring homomorphism $R\to L$. Let $u\in\cU$. Then $u(P)$ is a root of the polynomial obtained from $G_u$ by substituting $x$ for $s$, which is monic with $\fP$-integral coefficients; so $u(P)$ is $\fP$-integral. From $\pi_i(P)^e=\psi_i(P)\tau(P)$ we get $e\,v(\pi_i(P))\ge1$, so $v(\pi_i(P))>0$ and therefore $v(\pi_i(P))\ge1$, because $v$ takes integral values on $L^\times$. Now each term $c_\alpha(P)\tau(P)^{\alpha_0}\prod_i\pi_i(P)^{\alpha_i}$ of $m(P)$ has valuation at least $\alpha_0+\dots+\alpha_\ell=N$.
\end{proof}

\begin{remarks}\label{rem:local}
(1) \emph{Why a certificate.} That $m$ vanishes to order $N$ along $E$ is a statement over $\Qbar$. It implies $v_\fP(m(P))\ge N$ at the primes $\fP$ dividing $\tau(P)$ for all $\fP$ outside some finite set, by extending the curve and the functions to a model over a ring of $S$-integers; the earlier treatments use this outside a finite set of primes of bad reduction, which they describe through a model of the curve and the functions but do not compute (\cite[(20)]{E91}; \cite[\S6.6 and (6.19)]{vF99}; \cite[Lemma~2]{Su04}, where the existence of the model is asserted). The idea of using a function that vanishes to a fixed order $N$ along the fibres, so that each prime of the radical is counted with weight $\frac1N$ of a local height, is van Frankenhuysen's \cite[\S6.7]{vF99}. The certificate is an identity in $R$ which exhibits $m$ as an element of the $N$-th power of the ideal generated by $\tau$ and the $\pi_i$, with $\pi_i^e\in\tau R$, and the lemma shows that it holds its promise at every prime at which the finitely many functions $\psi_i$, $c_\alpha$ take integral values. The functions $\pi_i$ need no integrality condition: their values are integral because their $e$-th powers are.

(2) \emph{Where the field of the point enters.} The step from $v(\pi_i(P))>0$ to $v(\pi_i(P))\ge1$ uses the valuation of the field $L$ over which $P$ is defined, normalized to have value group $\Z$. With the valuation of a subfield the conclusion fails. In the example of Proposition~\ref{prop:J}(a) below take $P=(2,\sqrt{31})$, so that $t=32$, $L=\Q(\sqrt{31})$, $N=5$ and $m(P)=2^5\cdot31^2\sqrt{31}/33^4$. The prime $31$ divides $t-1$ exactly once, and the $31$-adic valuation of $\Q$, extended to $L$, takes the value $\frac52<N$ at $m(P)$. For the prime $\fP$ of $L$ above $31$, which is ramified, $v_\fP(t-1)=2$ and $v_\fP(m(P))=5$; so Lemma~\ref{lem:local} holds, with equality.

(3) \emph{The excluded primes.} In Lemma~\ref{lem:local} the primes of $T$ cannot be omitted in general: see Remarks~\ref{rem:J}(1) for the prime $2$.
\end{remarks}

\subsection{The inequality}

\begin{theorem}[radical inequality]\label{thm:radical}
Let $\cD$ be a datum for $f$. For every finite extension $L/K$ and every $P\in C(L)\setminus\Sigma_\cD$,
\[
r_L(f(P))\;\le\;\frac jN\,h(f(P))+\frac{\kappa_m}{N}+\lambda_T .
\]
\end{theorem}

The proof has the architecture of \cite[\S6.7]{vF99}, which goes back to \cite[(17)--(23)]{E91}: the primes outside a finite set that occur in the radical of $f(P)$ are counted by the finite part of the height of an auxiliary function, and this height is compared with $h(f(P))$. Here there is one auxiliary function, the finite set is $T$, and the comparison is Lemma~\ref{lem:A}.

\begin{proof}
Let $t=f(P)$; then $t\in L\setminus\{0,1,-1\}$ and $m(P)\in L^\times$. A prime $\fp$ of $K$ has the primes $\fP$ of $L$ above it with $\sum_{\fP\mid\fp}\log N\fP\le[L:K]\log N\fp$; so the primes of $L$ above $T$ contribute at most $\frac{[L:K]}{d_L}\sum_{\fp\in T}\log N\fp=\lambda_T$ to $r_L(t)$. At every other prime $\fP$ counted in $r_L(t)$ we have $v_\fP(m(P))\ge N$ by Lemma~\ref{lem:local}, so by \ref{H2} these primes contribute at most $\frac1Nh(m(P))$. By Lemma~\ref{lem:A}, applied to $s$, $j$ and the single function $u=m$,
\[
h(m(P))\le j\,h(s(P))+h(1:\cA_m)+\log(2(j+1)),
\]
and $h(s(P))=h(t+1)\le h(t)+\log2$ by \ref{H1}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Lemma~\ref{lem:exist}(iii) there is a nonzero $m$ in $\cL(jF-NE)$; by Lemma~\ref{lem:exist}(ii) every such $m$ is part of a datum, in which the nonzero elements of $\cU$ are among $\psi$, $c_0$, $c_1$ and the polynomials $G_u$ are minimal polynomials; and Theorem~\ref{thm:radical} gives \eqref{eq:A}.
\end{proof}

\section{Height bounds from an \texorpdfstring{$abc$}{abc} inequality}\label{sec:heights}

The next theorem is Elkies's deduction \cite[p.~102]{E91} with the inequality of Theorem~\ref{thm:radical} in place of his inequality~(10); since the error term is now a constant, the conclusion is a closed formula.

\begin{theorem}[height bound]\label{thm:E}
Let $\cD$ be a datum for $f$, let $L/K$ be a finite extension, and suppose that $\abc{L}{\eps}{\fA}$ holds with $(1+\eps)j<N$. Then for every $P\in C(L)\setminus\Sigma_\cD$,
\[
h(f(P))\;\le\;\frac{\fA+(1+\eps)\bigl(\kappa_m/N+\lambda_T\bigr)}{1-(1+\eps)j/N}.
\]
\end{theorem}

\begin{proof}
Insert the inequality of Theorem~\ref{thm:radical} into $h(t)\le(1+\eps)r_L(t)+\fA$ for $t=f(P)$ and solve for $h(t)$.
\end{proof}

\begin{remarks}\label{rem:afterE}
(1) The hypothesis $(1+\eps)j<N$ and Lemma~\ref{lem:exist}(i) give $\delta/D\le j/N<1$. So $\delta<D$, which is Elkies's condition \cite[(7)]{E91}, and then $2g-2\ge D-\delta>0$: the theorem is about curves of genus at least two.

(2) Let $g\ge2$ and let $f$ be a Belyi map, so that $\delta=D+2-2g<D$; since each of the three fibres is nonempty, $\delta\ge3$ and $D\ge2g+1$ (compare Javanpeykar and Voight \cite[Proposition~2.5]{JV19}). Let $\eps>0$ with $(1+\eps)\delta<D$. Choose an integer $\nu\ge1$ with $(1+\eps)(\delta+1/\nu)<D$ and put $N=\nu D$, $j=\nu\delta+1$. Then $jD-N\delta=D\ge g$ and $(1+\eps)j<N$, so by Lemma~\ref{lem:exist} there is a datum with these $N$ and $j$.

(3) At the points $P$ with $f(P)\in\{0,1,-1\}$ the bound holds trivially, because $h(f(P))=0$. The other points of $\Sigma_\cD$ in $C(\Qbar)$ are the poles of $f$ and the zeros of $m$ outside $E$; of the latter there are at most $jD-N\delta$.
\end{remarks}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
The first assertion is Theorem~\ref{thm:E} for the datum constructed in the proof of Theorem~\ref{thm:A}; the second is Remarks~\ref{rem:afterE}(2).
\end{proof}

\subsection{Heights of other functions}

Theorem~\ref{thm:E} bounds the height of $f(P)$. The next proposition passes from the height of $f(P)$ to the height of $P$ with respect to any finite set of functions, for instance the coordinates of a projective embedding, again with an explicit constant.

\begin{proposition}\label{prop:G}
Let $x_1,\dots,x_M\in K(C)$ and let $H_0$ be an effective divisor on $C$ with $\divv(x_i)+H_0\ge0$ for every $i$ with $x_i\ne0$. Let $\gamma,k_0\ge1$ be integers and $g_0$ a nonzero element of $\cL(k_0F-\gamma H_0)$; one exists if $k_0D-\gamma\deg H_0\ge g$. For every monomial $\mu$ of degree $\gamma$ in $1,x_1,\dots,x_M$ the function $g_0\mu$ lies in $\cL(k_0F)$. Let $\cA_x\subset K$ be the set of the coefficients of the minimal polynomials over $K(s)$ of these functions $g_0\mu$, and $C_x=h(1:\cA_x)+\log(2(k_0+1))$. Then for every finite extension $L/K$ and every $P\in C(L)$ outside $\supp F\cup\supp H_0$ with $g_0(P)\ne0$,
\[
\gamma\,h(1:x_1(P):\dots:x_M(P))\;\le\;k_0\,h(s(P))+C_x ,
\]
and $h(s(P))\le h(f(P))+\log2$ if $f(P)\ne\infty$, while $s(P)=0$ if $f(P)=\infty$.
\end{proposition}

\begin{proof}
A monomial $\mu$ of degree $\gamma$ has $\divv(\mu)\ge-\gamma H_0$, so $\divv(g_0\mu)\ge-k_0F$. At $P$ the functions $x_i$ and $g_0$ are regular and $g_0(P)\in L^\times$, so the numbers $(g_0\mu)(P)$ are the monomials of degree $\gamma$ in $1,x_1(P),\dots,x_M(P)$, multiplied by one nonzero factor. By \ref{H4} and \ref{H3} the left side of the inequality is at most $h(1:((g_0\mu)(P))_\mu)$, which Lemma~\ref{lem:A}, applied to $s$, $k_0$ and the functions $g_0\mu$, bounds by the right side. The last assertion is \ref{H1}.
\end{proof}

\section{Belyi maps and computability}\label{sec:belyi}

\subsection{Belyi's algorithm in polynomial form}\label{ssec:belyialg}

\begin{proposition}\label{prop:belyi}
Let $S\subset\Qbar$ be a finite set that is stable under $\Gal(\Qbar/\Q)$. The following procedure terminates and returns a nonconstant polynomial $\beta\in\Q[t]$ such that $\beta(S)\subseteq\{0,1\}$ and $\beta(\xi)\in\{0,1\}$ for every root $\xi$ of $\beta'$. The procedure keeps a polynomial $\beta$ and a finite Galois-stable set $S_1\subset\Qbar$ that contains $\beta(S)$ and the values of $\beta$ at the roots of $\beta'$; initially $\beta=t$ and $S_1=S$.

\emph{Stage 1.} While $S_1\not\subset\Q$: let $e>1$ be the largest degree over $\Q$ of an element of $S_1$ and $\mu$ the minimal polynomial over $\Q$ of such an element; replace $\beta$ by $\mu\circ\beta$ and $S_1$ by $\mu(S_1)\cup\{\mu(\xi):\mu'(\xi)=0\}$.

\emph{Stage 2.} If $S_1$ is empty, stop. If $S_1=\{a\}$, replace $\beta$ by $\beta-a$ and stop. Otherwise compose $\beta$ with the affine map that sends $\min S_1$ to $0$ and $\max S_1$ to $1$, and transform $S_1$ accordingly, so that $\{0,1\}\subseteq S_1\subset[0,1]$. While $S_1\ne\{0,1\}$: choose $\frac a{a+b}\in S_1\setminus\{0,1\}$ with integers $a,b\ge1$, put
\[
Q(t)=\frac{(a+b)^{a+b}}{a^ab^b}\,t^a(1-t)^b ,
\]
and replace $\beta$ by $Q\circ\beta$ and $S_1$ by $Q(S_1)$.
\end{proposition}

\begin{proof}
The property of $S_1$ is preserved by each step, by the chain rule: the values of $\mu\circ\beta$ at the roots of its derivative are the images under $\mu$ of such values of $\beta$, and the values of $\mu$ at the roots of $\mu'$. In Stage~1, $\mu$ has rational coefficients, so the degree of $\mu(\theta)$ is at most that of $\theta$; the $e$ conjugates of the chosen element lie in $S_1$ and are sent to $0$; and $\mu(\xi)$ has degree at most $e-1$ for a root $\xi$ of $\mu'$. So no element of degree above $e$ appears, and the number of elements of degree $e$ in $S_1$ drops by at least $e$; the largest degree, and the number of elements of that degree, decrease lexicographically, and Stage~1 terminates. In Stage~2, $Q$ maps $[0,1]$ into itself with $Q(0)=Q(1)=0$ and $Q(\frac a{a+b})=1$, and the roots of $Q'$ lie in $\{0,1,\frac a{a+b}\}$; so the values of $Q$ at the roots of $Q'$ lie in $\{0,1\}\subseteq Q(S_1)$, and the new set $Q(S_1)$ contains $0$ and $1$, lies in $[0,1]$, and has fewer elements than $S_1$, because $0$ and $1$ have the same image. At the end $S_1\subseteq\{0,1\}$.
\end{proof}

The two stages are those of Belyi's proof \cite[\S4, proof of Theorem~4]{Be79}, which works with polynomials with rational coefficients throughout: its first step composes minimal polynomials and terminates because their degrees decrease, and its second step uses the polynomials $Q$, with positive exponents, after a linear change of variables that puts the point at $\frac a{a+b}\in(0,1)$. Stage~1 is taken in the form of \cite[Theorem~6.1, Step~2]{vF99}, where the minimal polynomial of one element of largest degree is used, and the two counts that prove termination are those of \cite[Theorem~6.1, Steps~2 and~3]{vF99}. The bookkeeping with one Galois-stable set $S_1$, normalized once into $[0,1]$, which $Q$ preserves, comes from the earlier draft of this paper (Section~\ref{sec:prov}).

\begin{corollary}\label{cor:belyi}
Let $\varphi\in K(C)$ be nonconstant, let $S$ be the union of the $\Gal(\Qbar/\Q)$-orbits of the finite branch values of $\varphi$, and $\beta$ the polynomial of Proposition~\ref{prop:belyi}. Then $f=\beta\circ\varphi\in K(C)$ is a Belyi map.
\end{corollary}

\begin{proof}
If $f$ is ramified at a geometric point $P$ with $f(P)\ne\infty$, then $\varphi(P)$ is finite, and either $\varphi$ is ramified at $P$, so that $\varphi(P)\in S$ and $f(P)\in\beta(S)$, or $\beta'$ vanishes at $\varphi(P)$. In both cases $f(P)\in\{0,1\}$. This is the first step of Belyi's proof \cite[\S4]{Be79}; compare \cite[p.~102]{E91} and \cite[Theorem~6.1, Step~1]{vF99}.
\end{proof}

\begin{remark}\label{rem:belyideg}
The degrees are large already in simple cases. For the curve $y^2=x^5-x+1$ and $\varphi=x$ the procedure returns $\beta$ of degree $62500$, so that $f$ has degree $D=125000$ and $\delta=124998$ (a computation, Section~\ref{sec:prov}); Theorem~\ref{thm:E} then needs $\eps<1/62499$. For $y^2=x^5-1$ the map $x^5$ of degree $10$ is a Belyi map (Section~\ref{sec:examples}).
\end{remark}

\subsection{Computability}

\begin{theorem}\label{thm:compute}
Let $C$ be the smooth projective model of an absolutely irreducible affine plane curve $G(X,Y)=0$, $G\in K[X,Y]$, of genus $g\ge2$; functions on $C$ are represented as rational expressions in $X$ and $Y$ modulo $G$. There are algorithms for the following tasks.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Compute a Belyi map $f\in K(C)$, its degree $D$, the divisors $E$ and $F$, and $\delta$.
\item Given integers $N,j\ge1$ with $jD-N\delta\ge g$, compute a datum $\cD$ for $f$ with these $N$ and $j$, of the kind described in Lemma~\ref{lem:exist}(ii), together with $T$, $\cA_m$ and $\Sigma_\cD$.
\item Given integers $\gamma,k_0\ge1$ with $k_0D-\gamma(2g-2)\ge g$, compute a basis $\omega_0,\dots,\omega_{g-1}$ of the regular differentials of $C$, the divisor $H_0=\divv(\omega_0)$, a nonzero $g_0\in\cL(k_0F-\gamma H_0)$ with its zeros, and the constant $C_x$ of Proposition~\ref{prop:G} for the functions $x_i=\omega_i/\omega_0$.
\end{enumerate}
\end{theorem}

The proof of (2) follows that of Lemma~\ref{lem:exist}(ii), with the Chinese remainder theorem and the arithmetic of ideals replaced by linear algebra in Riemann--Roch spaces, for which bases can be computed (Hess \cite{He02}). The step that needs an argument is a bound for the poles of $c_0$ and $c_1$, which turns their existence into the solvability of a finite linear system.

\begin{proof}
(1) Apply Corollary~\ref{cor:belyi} to $\varphi=X$. The finite branch values of $\varphi$, their conjugates, the minimal polynomials and the sets $S_1$ are computed by exact arithmetic with algebraic numbers; $D$, $E$, the indices $e_Q$, $F$ and $\delta$ are read off from the factorization of the divisors of $f$, $f-1$ and $f+1$.

(2) \emph{The function $m$.} Compute a basis of $\cL(jF-NE)$ and take a nonzero element; the space is nonzero by Lemma~\ref{lem:exist}(iii).

\emph{The function $\pi$.} Choose an integer $a$ with $aD\ge2\delta+2g-1$. For each closed point $Q$ of $E$ the divisors $aF-E$ and $aF-E-Q$ have degree at least $2g-1$, so by the Riemann--Roch theorem $\cL(aF-E-Q)$ is a proper subspace of $\cL(aF-E)$. A vector space over an infinite field is not a finite union of proper subspaces, and an element $\pi$ of $\cL(aF-E)$ outside all the $\cL(aF-E-Q)$ is found among the vectors $\sum_i\lambda^{i-1}b_i$, $\lambda=0,1,2,\dots$, for a basis $(b_i)$: each proper subspace lies in a hyperplane, which contains at most $\dim\cL(aF-E)-1$ of these vectors. Then $\pi\in R$ and $\ord_Q\pi=1$ at every point $Q$ of $E$. Put $e=\max_Qe_Q$ and $\psi=\pi^e/\tau$.

\emph{The functions $c_0$, $c_1$.} Let $B_\pi=\sum_Q(\ord_Q\pi)\,Q$ be the divisor of the zeros of $\pi$ at the closed points $Q$ that lie neither on $E$ nor on $F$. Since $\pi$ has at most $aD$ zeros, of which $\delta$ lie on $E$, we have $\deg B_\pi\le aD-\delta$. Choose integers $b$, $b'$ with $bD\ge N(aD-\delta)+2g-1$ and $b'\ge\max(j,b+3N)+NaD$. We claim that there are $c_1\in\cL(bF)$ and $c_0\in\cL(b'F)$ with $c_0\pi^N+c_1\tau^N=m$. Indeed, $bD\ge2g-1$ and $\deg(bF-NB_\pi)\ge2g-1$, so by the Riemann--Roch theorem $\dim\cL(bF)-\dim\cL(bF-NB_\pi)=N\deg B_\pi$, which is the dimension over $K$ of $\bigoplus_Q\cO_{C,Q}/\fm_Q^{N\ord_Q\pi}$, the sum over the points $Q$ of $B_\pi$; as $\cL(bF-NB_\pi)$ is the kernel of the restriction map from $\cL(bF)$ to this sum, that map is surjective. As $\tau$ is a unit at the points of $B_\pi$, there is therefore $c_1\in\cL(bF)$ such that $m-c_1\tau^N$ vanishes at each point $Q$ of $B_\pi$ to order at least $N\ord_Q\pi$. It also vanishes to order at least $N=N\ord_Q\pi$ at the points of $E$, because $m$ and $\tau^N$ do. So $c_0=(m-c_1\tau^N)/\pi^N$ lies in $R$, and its poles lie on $F$. At a point $Q$ of $F$ we have $\ord_Q(m-c_1\tau^N)\ge-\max(j,b+3N)\,e_Q$, because $(m)_\infty\le jF$, $(c_1)_\infty\le bF$ and $(\tau)_\infty=3F$, and $\ord_Q\pi\le aD$; so $\ord_Qc_0\ge-\max(j,b+3N)\,e_Q-NaD\ge-b'e_Q$, that is, $c_0\in\cL(b'F)$. This proves the claim. The pairs $(c_0,c_1)$ with $c_0\pi^N+c_1\tau^N=m$ in $\cL(b'F)\times\cL(bF)$ are the solutions of a system of linear equations over $K$, which is therefore solvable, and a solution is computed.

\emph{The rest.} The minimal polynomials of $m$, $\psi$, $c_0$, $c_1$ over $K(s)$ are computed by linear algebra in the $K(s)$-vector space $K(C)$ of dimension $D$; $T$ is obtained by factoring the denominators of their coefficients, and $\Sigma_\cD$ from the divisors of $m$, $f$, $f-1$ and $f+1$.

(3) The differential $dX$ is not zero, and its divisor is $H=\sum_Q(e_Q(X)-1)\,Q-2\,(X)_\infty$, the sum over the closed points $Q$ of $C$, where $e_Q(X)$ is the ramification index of $X$ at $Q$; it is read off from the fibres of $X$ over its branch values and over $\infty$, which were found in (1). The products of $dX$ with the elements of a basis of $\cL(H)$ form a basis $\omega_0,\dots,\omega_{g-1}$ of the regular differentials, and $H_0=\divv(\omega_0)$ is the sum of $H$ and the divisor of the first element of that basis. The space $\cL(k_0F-\gamma H_0)$ is not zero by Riemann's inequality; a nonzero element $g_0$ is taken from a basis, and its zeros are read off from its divisor. The minimal polynomials over $K(s)$ of the functions $g_0\mu$ of Proposition~\ref{prop:G}, and with them $C_x$, are computed as before.
\end{proof}

\section{An example: the curve \texorpdfstring{$y^2=x^5-1$}{y2=x5-1}}\label{sec:examples}

Let $C$ be the smooth projective model over $\Q$ of $y^2=x^5-1$. It has genus $2$ and one point $\infty$ at infinity, at which $x$ has a pole of order $2$ and $y$ a pole of order $5$.

\begin{proposition}\label{prop:J}
The function $f=x^5$ is a Belyi map on $C$ with $D=10$ and $\delta=8$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item With $s=1/(x^5+1)$, the triple
\[
N=5,\qquad j=4,\qquad m=x^5y^5s^4
\]
is part of a datum for $f$ with $T=\{2\}$, $\lambda_T=\log2$, $\kappa_m=\log44800$ and $\Sigma_\cD=f^{-1}(\{0,1,\infty,-1\})$. Consequently, by Theorem~\ref{thm:radical}, for every number field $L$ and every $(x,y)\in C(L)$ with $xy\ne0$ and $x^5\ne-1$,
\[
r_L(x^5)\;\le\;4\,h(x)+\tfrac15\log1433600 ,\qquad \tfrac15\log1433600=2.8351\ldots
\]
\item A direct count gives a better constant: for every number field $L$ and every $(x,y)\in C(L)$ with $xy\ne0$,
\begin{equation}\label{eq:J1}
r_L(x^5)\;\le\;4\,h(x)+\tfrac12\log2 ,\qquad \tfrac12\log2=0.3465\ldots
\end{equation}
with equality at the points $(-1,\pm\sqrt{-2})$ for $L=\Q(\sqrt{-2})$.
\item If $\abc{L}{\eps}{\fA}$ holds with $\eps<\frac14$, then for every point $(x,y)\in C(L)$ other than $\infty$,
\begin{equation}\label{eq:J2}
h(x)\;\le\;\frac{\fA+(1+\eps)\cdot\frac12\log2}{1-4\eps}.
\end{equation}
\end{enumerate}
\end{proposition}

Part (a) is the construction of Section~\ref{sec:radical} on this curve, with every object of Definition~\ref{def:datum} written out; we use it to illustrate and to test Lemmas~\ref{lem:A} and~\ref{lem:local} (Remarks~\ref{rem:local} and~\ref{rem:J}). Part (b) is the count by which Darmon and Granville deduce from the $abc$ conjecture the Fermat--Catalan conjecture, on the solutions in coprime integers of generalized Fermat equations with three exponents whose reciprocals have sum less than $1$ \cite[\S5.2, pp.~532--533]{DG95}; here it is carried out with heights, for the points over number fields. It applies because $x^5$ and $1-x^5=-y^2$ are a fifth power and a square in the function field: the primes at which $x^5$ is close to $0$, $1$ and $\infty$ contribute $\frac15$, $\frac12$ and $\frac1{10}$ of $h(x^5)$, in all $\frac45=\frac\delta D$. Both inequalities have the leading term $4h(x)=\frac\delta D\,h(x^5)$. The constants differ: the general construction does not give the best one.

\begin{proof}
The fibre of $f$ over $0$ consists of the two points $(0,\pm\sqrt{-1})$, at which $x$ is a local parameter, so $e_Q=5$; the fibre over $1$ consists of the five points $(\zeta,0)$, $\zeta^5=1$, at which $y$ is a local parameter and $f-1=y^2$, so $e_Q=2$; the fibre over $\infty$ is the point $\infty$ with $e_Q=10$. So $\delta=8=D+2-2g$, and $f$ is a Belyi map. (Under the isomorphism over $\Qbar$ of $C$ with the curve $y^2+y=x^5$ of Moret-Bailly \cite[7.1]{MB90}, it is the Belyi function $-4x^5$ of degree $10$ noted by Elkies \cite[p.~106]{E91}.) The fibre $F$ over $-1$ consists of the ten points with $x^5=-1$, $y^2=-2$. We have $1-s=x^5s$ and $1-2s=y^2s$, so $\tau=x^5y^2s^3$.

(a) The divisor of $m$ is $5E-4F$: the orders of $m$ are $5$ at $(0,\pm\sqrt{-1})$, $5$ at $(\zeta,0)$, $-10-25+40=5$ at $\infty$, and $-4$ at the points of $F$. For the certificate take $e=10$, $\pi_1=x^2ys$ and $\pi_2=xys$; these are regular outside $F$ (at $\infty$ their orders are $1$ and $3$), and
\[
m=\pi_1^5+\pi_2^5,\qquad \pi_1^{10}=\tau\,(1-s)^3(1-2s)^4,\qquad \pi_2^{10}=\tau\,s^2(1-s)(1-2s)^4 ,
\]
as one sees by substituting $x^5=(1-s)/s$ and $y^2=(1-2s)/s$. So $\psi_1=(1-s)^3(1-2s)^4$ and $\psi_2=s^2(1-s)(1-2s)^4$ are polynomials in $s$ with integral coefficients, the coefficients $c_\alpha$ are $0$ or $1$, and the polynomials $G_u$ can be taken to be $Z-\psi_i$, $Z-1$ and $Z$. Hence $T$ consists of the prime $2$ alone. The square of $m$ is
\[
m^2=s(1-s)^2(1-2s)^5=s-12s^2+61s^3-170s^4+280s^5-272s^6+144s^7-32s^8 ,
\]
and $m\notin\Q(s)$, since $m$ is $y$ times an element of $\Q(x)$. So the minimal polynomial of $m$ over $\Q(s)$ is $Z^2-m^2$, $h(1:\cA_m)=\log280$, and $\kappa_m=4\log2+\log10+\log280=\log44800$. The zeros of $m$ lie on $E$, so $\Sigma_\cD$ is as stated. Theorem~\ref{thm:radical} gives the inequality of (a), with $\frac{\kappa_m}5+\log2=\frac15\log1433600$ and $\frac45h(x^5)=4h(x)$.

(b) Let $t=x^5$, so that $1-t=-y^2$ and $t\notin\{0,1\}$. Let $\fP$ be a prime of $L$ counted in $r_L(t)$, and $v=v_\fP$. If $v(t)>0$, then $v(t)=5v(x)\ge5$. If $v(t)<0$, then $2v(y)=v(1-t)=v(t)=5v(x)$, so $v(x)$ is even and $v(1/t)\ge10$. If $v(t)=0$, then $v(1-t)>0$ and $v(1-t)=2v(y)\ge2$. By \ref{H2}, applied to $t$, $1/t$ and $1-t$, and by \ref{H1}, the primes of these three kinds contribute at most $\frac15h(t)$, $\frac1{10}h(t)$ and $\frac12(h(t)+\log2)$ to $r_L(t)$. The sum is $\frac45h(t)+\frac12\log2=4h(x)+\frac12\log2$. Equality holds at $(-1,\pm\sqrt{-2})$: there $t=-1$ and $h(x)=0$, and the only prime of $L=\Q(\sqrt{-2})$ counted in $r_L(-1)$ is the prime above $2$, which is ramified and has norm $2$; so $r_L(-1)=\frac12\log2$.

(c) Inserting \eqref{eq:J1} into $h(t)\le(1+\eps)r_L(t)+\fA$ for $t=x^5$ gives $\bigl(1-\frac45(1+\eps)\bigr)\,5h(x)\le\fA+(1+\eps)\frac12\log2$, and $5\bigl(1-\frac45(1+\eps)\bigr)=1-4\eps$. At the affine points with $xy=0$, $x$ is $0$ or a root of unity and $h(x)=0$.
\end{proof}

\begin{remarks}\label{rem:J}
(1) \emph{The prime $2$.} For the datum of Proposition~\ref{prop:J}(a), the conclusion of Lemma~\ref{lem:local} fails at the prime above $2$ for the point $P=(3,11\sqrt2)$ over $L=\Q(\sqrt2)$: here $t=243$ and $v_\fP(t-1)=v_\fP(2\cdot11^2)=2$, but $v_\fP(m(P))=5-16=-11$, since $x^5+1=244=4\cdot61$.

(2) \emph{Numerical tests.} The inequality of part (a) and inequality \eqref{eq:J1} were tested at $7240$ points $(x_0,\sqrt{x_0^5-1})$ with $x_0\in\Q$, among them all those with $x_0=\frac ab\ne\pm1$ and $1\le|a|,b\le60$, and at $1452$ such points with $x_0$ in a quadratic field (Section~\ref{sec:prov}). They hold at all of them. At these points, which do not include the points of equality with $x_0=-1$, the largest value of $r_L(x_0^5)-4h(x_0)$ is $0.34634\ldots$, at $x_0=-\frac{9997}{9998}$, where it equals $\log\frac{9997}{9998}+\frac12\log\bigl(1+\bigl(\frac{9997}{9998}\bigr)^5\bigr)$; and $\frac12\log2=0.34657\ldots$
\end{remarks}

\section{Consequences of Alp\"oge's announced \texorpdfstring{$abc$}{abc} inequalities}\label{sec:announced}

The results of the preceding sections turn any inequality $\abc{L}{\eps}{\fA}$ with explicit $\fA$ into explicit height bounds. In this section we insert the inequalities that L.~Alp\"oge and an anonymous collaborator announced on 7~December 2026 \cite{A}. They are published as statements in the language of the Lean proof assistant with Mathlib; the proofs have not yet been released. Each statement of this section that uses them carries the words ``from the announced Theorem~\ref{thm:announced}''.

\subsection{The inequalities}

\begin{theorem}[L.~Alp\"oge and an anonymous collaborator, announced \cite{A}]\label{thm:announced}
For integers $n\ge0$ and $r\ge1$ put $\eps_n=\frac1{n+1}$ and
\begin{gather*}
\sA(r,n)=2^{2^{((r+3)!)^{160}(n+2)^2}},\qquad \sE'(r,n)=2^{((r+3)!)^{160}(n+2)^2},\qquad \sE(n)=2^{2^{13}(n+2)},\\
\sT(n)=2^{2^{2^{16}(n+2)}},\qquad \sS(n)=2^{(4096(n+1))^{864}},\qquad \sK(n)=2^{2^{2^{12n+90}}}.
\end{gather*}
Then the following hold for every $n\ge0$.
\begin{enumerate}[label=\textup{(A\arabic*)},leftmargin=*]
\item \emph{(Relative form, fixed degree.)} For all number fields $k\subseteq L$ with $[L:k]=r$:
\[\abc{L}{\eps_n}{\ (1+\eps_n)\,\dd(L)+\sA(r,n)\bigl(\dd(k)+(1+\log d_k)^{\sE'(r,n)}\bigr)}.\]
For $k=\Q$ this reads $\abc{L}{\eps_n}{(1+\eps_n)\,\dd(L)+\sA(d_L,n)}$.
\item \emph{(Slope one, all fields.)} For every number field $L$: $\abc{L}{\eps_n}{\ \sE(n)\,\dd(L)+\sT(n)(1+\log d_L)^{\sE(n)}}$.
\item \emph{(Slope two, all fields.)} For every number field $L$: $\abc{L}{1+\eps_n}{\ (2+\eps_n)\,\dd(L)+\sS(n)(1+\log d_L)^{2^{60}}}$.
\item \emph{(Rational numbers.)} For all coprime positive integers $a,b$: $a+b\le\sK(n)\,\rad(ab(a+b))^{1+\eps_n}$.
\end{enumerate}
\end{theorem}

The inequality (A1) has the coefficient $1+\eps_n$ of $\dd(L)$ and is relative to a subfield; for $k=\Q$ it is, in logarithmic form, the uniform $abc$ conjecture of Granville and Stark \cite[p.~510]{GS00} with a constant that depends on the degree of the field (they note that Elkies's argument needed no uniformity in the field). The inequalities (A2) and (A3) hold for all number fields, with a dependence on the degree that is polynomial in $\log d_L$; (A3) has far smaller constants than (A2), at the price of $\eps>1$. The inequality (A4) is the case of $\Q$ in its classical form.

\begin{remark}[the Lean text]\label{rem:lean}
The statements are taken from the archive \cite{A}. Each file opens a namespace that bears its own name; we give the names of declarations inside it. (A1) is the declaration \path{Arithmetic.FixedDegree.AbcRelativeFixedDegree} of the file \path{AbcInequalityRelative.lean}; (A2) and (A3) are \path{Arithmetic.ConstantSlope.SlopeOneExplicit} and \path{Arithmetic.ConstantSlope.SlopeTwoExplicit} of the same file; (A4) is \path{AbcStatement.AbcInequality} of \path{AbcInequalityRationals.lean}. The archive names no version of Mathlib; we read the definitions in the version of 8~December 2026. In these files, \path{absoluteLogHeight} of $x$ is \texttt{logHeight\textsubscript{1}} of $x$ divided by the degree of the field, which with Mathlib's definition of \texttt{logHeight\textsubscript{1}} for number fields (the logarithm of $\prod_w\max(1,|x|_w)^{n_w}$) is our $h(x)$; \path{logarithmicRadical} of $x$ is the sum of $\log N\fP$ over the primes $\fP$ of the ring of integers at which $x$ or $x-1$ has valuation different from that of $1$, divided by the degree, which is our $r_L(x)$; and \path{discr} is the discriminant. The file \path{AbcInequalityFields.lean} states three further inequalities, each of which follows from (A1) or (A2).
\end{remark}

\begin{lemma}[from the announced Theorem~\ref{thm:announced}(A4)]\label{lem:Q}
For every $n\ge0$ the inequality \[\abc{\Q}{\eps_n}{\log\sK(n)}\] holds, where $\log\sK(n)=2^{2^{12n+90}}\log2$.
\end{lemma}

\begin{proof}
Let $t=a/c\in\Q\setminus\{0,1\}$ in lowest terms with $c>0$. The integers $a$, $c-a$, $c$ are nonzero and pairwise coprime, and one of $|a|$, $|c-a|$, $c$ is the sum of the other two: $c=a+(c-a)$ if $0<a<c$, $c-a=c+|a|$ if $a<0$, and $a=c+(a-c)$ if $a>c$. By (A4), $\max(|a|,|c-a|,c)\le\sK(n)\rad(|a(c-a)c|)^{1+\eps_n}$. Now $h(t)=\log\max(|a|,c)$, and $\log\rad(|a(c-a)c|)=r_\Q(t)$, because $v_p(t)\ne0$ exactly when $p$ divides $ac$ and $v_p(1-t)\ne0$ exactly when $p$ divides $(c-a)c$. This is the observation of Elkies \cite[p.~99]{E91} that the integral and the rational forms of $abc$ over $\Q$ agree, with the constant kept.
\end{proof}

\subsection{Height bounds: effective Mordell}

\begin{corollary}[from the announced Theorem~\ref{thm:announced}]\label{cor:announced}
Let $\cD$ be a datum for $f$, let $n\ge0$ be an integer, $L/K$ a finite extension and $P\in C(L)\setminus\Sigma_\cD$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $(n+2)j<(n+1)N$, then with $\eta_n=1-\frac{(n+2)j}{(n+1)N}$,
\[
h(f(P))\le\frac1{\eta_n}\Bigl(\fA+(1+\eps_n)\bigl(\tfrac{\kappa_m}{N}+\lambda_T\bigr)\Bigr),
\]
where $\fA$ is any of the following: $(1+\eps_n)\dd(L)+\sA(r,n)\bigl(\dd(k)+(1+\log d_k)^{\sE'(r,n)}\bigr)$ for a subfield $k$ of $L$ with $[L:k]=r$ (for $k=\Q$ this is $(1+\eps_n)\dd(L)+\sA(d_L,n)$); $\sE(n)\dd(L)+\sT(n)(1+\log d_L)^{\sE(n)}$; and, if $L=\Q$, $2^{2^{12n+90}}\log2$.
\item If $(2n+3)j<(n+1)N$, then with $\eta'_n=1-\frac{(2n+3)j}{(n+1)N}$,
\[
h(f(P))\le\frac1{\eta'_n}\Bigl((2+\eps_n)\dd(L)+\sS(n)(1+\log d_L)^{2^{60}}+(2+\eps_n)\bigl(\tfrac{\kappa_m}{N}+\lambda_T\bigr)\Bigr).
\]
\end{enumerate}
Moreover $\eta_n\ge\frac1{(n+1)N}$ and $\eta'_n\ge\frac1{(n+1)N}$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:E} with $\eps=\eps_n$ and (A1), (A2) or Lemma~\ref{lem:Q} for (i), and with $\eps=1+\eps_n$ and (A3) for (ii). The numerators of $\eta_n$ and $\eta'_n$ over the denominator $(n+1)N$ are positive integers.
\end{proof}

By Remarks~\ref{rem:afterE}(2), on a curve of genus at least two with a Belyi map $f$ there is a datum with $(n+2)j<(n+1)N$ as soon as $(1+\eps_n)\delta<D$. So part (i) bounds the height of $f(P)$ for the points $P$ of $C$ over every number field $L\supseteq K$, outside the finite set $\Sigma_\cD$.

\begin{corollary}[from the announced Theorem~\ref{thm:announced}]\label{cor:list}
In the situation of Theorem~\ref{thm:compute}, let $\cD$ be a datum computed as in part~(2) of that theorem, and let $n\ge0$ be an integer with $(n+2)j<(n+1)N$. Then a rational number $\mathbf H$ can be computed that is at least the right-hand side of Corollary~\ref{cor:announced}(i) for $L=K$; one has $h(f(P))\le\mathbf H$ for all $P\in C(K)\setminus\Sigma_\cD$, and the finite set $C(K)$ can be listed.
\end{corollary}

\begin{proof}
All quantities on the right-hand side of Corollary~\ref{cor:announced}(i) are now known, with $\fA$ taken from (A1) for $k=L=K$, from (A2), or from (A4) if $K=\Q$; so a rational upper bound $\mathbf H$ can be computed, and $h(f(P))\le\mathbf H$ for $P\in C(K)\setminus\Sigma_\cD$ by the corollary. The elements $t\in K$ with $h(t)\le\mathbf H$ are finite in number by Northcott's theorem and can be enumerated as in its classical proof (see \cite[\S1.6]{BG06}): the characteristic polynomial of $t$ over $\Q$, multiplied by the least positive integer that makes its coefficients integral, has Mahler measure $e^{d_Kh(t)}$, hence integral coefficients of absolute value at most $2^{d_K}e^{d_K\mathbf H}$, and one tests which of these finitely many polynomials have a root in $K$ of height at most $\mathbf H$ (see Doyle and Krumm \cite[Algorithm~1]{DK15} for an efficient method). For each such $t$ one computes the $K$-rational points of the fibre $f^{-1}(t)$, which has at most $D$ points. Together with the $K$-rational points of $\Sigma_\cD$ this is $C(K)$.
\end{proof}

The bound $\mathbf H$ is far beyond any feasible enumeration; Corollary~\ref{cor:list} is a statement about computability, as is the outline in \cite[\S5.1]{vF99}, of which it is a complete form over number fields.

\subsection{Vojta's inequality for points of bounded degree}

For $P\in C(\Qbar)$ let $K(P)$ be the field generated over $K$ by the coordinates of $P$, and $\dd(P)=\dd(K(P))$. Vojta conjectured $h_{K_C}(P)<(1+\eps)\,\dd(P)+O(1)$ for the algebraic points of a curve of genus at least two, $K_C$ a canonical divisor \cite[p.~IV]{V87}, as a case of his general conjecture for points of bounded degree \cite[Conjecture~2.1]{V98}. That an $abc$ conjecture for points of bounded degree, with truncated counting function and discriminant term, implies this for curves is derived by Vojta from Belyi's theorem and his Proposition~31.2 \cite[\S31, Theorem~31.1 and Proposition~31.2]{V11}, who attributes the case of rational points to van Frankenhuysen \cite{vF02}; and it is one half of an equivalence proved by Mochizuki \cite[Theorem~2.1]{Mo10}. Both proofs compare conductors and discriminants along a Belyi map on models, and their error terms are not made explicit; the comparison of conductors along the Belyi map \cite[Proposition~1.7(i)]{Mo10}, followed by the bound of the conductor by the height \cite[Proposition~1.6]{Mo10}, is what Theorem~\ref{thm:A} makes explicit. (We could not consult \cite{vF02} and rely on Vojta's account of it.) The next corollary is this implication for the zero divisor, with the constants of (A1) and with an explicit exceptional set. It uses that the constant of Theorem~\ref{thm:radical} does not depend on the field of the point, and Proposition~\ref{prop:G} to pass from the height of $f(P)$ to the height of the canonical image.

\begin{corollary}[from the announced Theorem~\ref{thm:announced}(A1)]\label{cor:vojta}
Let $g\ge2$ and let $f$ be a Belyi map of degree $D$ on $C$, so that $\delta=D+2-2g$. Let $\omega_0,\dots,\omega_{g-1}$ be a basis of the regular differentials of $C$, put $x_i=\omega_i/\omega_0$, $H_0=\divv(\omega_0)$, and $h_\Omega(P)=h(1:x_1(P):\dots:x_{g-1}(P))$. Let $\nu,\gamma\ge1$ and $n\ge0$ be integers with $(n+2)(\nu\delta+1)<(n+1)\nu D$, and put
\[
N=\nu D,\qquad j=\nu\delta+1,\qquad k_0=\Bigl\lceil\frac{\gamma(2g-2)+g}{D}\Bigr\rceil,\qquad \eta=1-\frac{(n+2)j}{(n+1)N},\qquad\sigma=\frac{k_0(1+\eps_n)}{\gamma\,\eta}.
\]
Let $\cD$ be a datum for $f$ with these $N$ and $j$, and let $g_0$, $C_x$ be as in Proposition~\ref{prop:G}. Then for every $P\in C(\Qbar)$ outside the finite set $\Sigma=\Sigma_\cD\cup\supp H_0\cup\{g_0=0\}$, with $r=[K(P):K]$,
\[
h_\Omega(P)\;\le\;\sigma\Bigl(\dd(P)+\frac{\sA(r,n)}{1+\eps_n}\bigl(\dd(K)+(1+\log d_K)^{\sE'(r,n)}\bigr)+\frac{\kappa_m}{N}+\lambda_T\Bigr)+\frac{k_0\log2+C_x}{\gamma}.
\]
Moreover
\begin{equation}\label{eq:sigma}
\sigma\;\le\;\frac{\bigl(2g-2+\frac{g+D-1}{\gamma}\bigr)(1+\eps_n)}{D-(1+\eps_n)(\delta+1/\nu)} ,
\end{equation}
and the right-hand side tends to $1$ as $n$, $\nu$ and $\gamma$ tend to infinity. So for every $\eps'>0$ the parameters can be chosen with $\sigma\le1+\eps'$.
In that case, with $B=(1+\eps')\bigl(\frac{\kappa_m}{N}+\lambda_T\bigr)+\frac{k_0\log2+C_x}{\gamma}$,
\[
h_\Omega(P)\;\le\;(1+\eps')\Bigl(\dd(P)+\sA(r,n)\bigl(\dd(K)+(1+\log d_K)^{\sE'(r,n)}\bigr)\Bigr)+B,\qquad r=[K(P):K],
\]
for all $P\in C(\Qbar)\setminus\Sigma$. If $C$ is given as in Theorem~\ref{thm:compute} and $\eps'$ is rational, then a Belyi map $f$, a basis $(\omega_i)$, parameters with $\sigma\le1+\eps'$, a datum, $g_0$, $\Sigma$ and $B$ can be computed.
\end{corollary}

\begin{proof}
The datum exists by Lemma~\ref{lem:exist}, since $jD-N\delta=D\ge g$ as in Remarks~\ref{rem:afterE}(2), and $g_0$ exists by Proposition~\ref{prop:G}, since $k_0D-\gamma(2g-2)\ge g$. Let $L=K(P)$, so that $P\in C(L)$ and $[L:K]=r$. Corollary~\ref{cor:announced}(i), with (A1) for the fields $K\subseteq L$, bounds $h(f(P))$ by $\frac1\eta$ times $(1+\eps_n)\dd(P)+\sA(r,n)(\dd(K)+(1+\log d_K)^{\sE'(r,n)})+(1+\eps_n)(\kappa_m/N+\lambda_T)$, and Proposition~\ref{prop:G} gives $\gamma\,h_\Omega(P)\le k_0(h(f(P))+\log2)+C_x$. Together these are the first inequality. For \eqref{eq:sigma}, use $\eta=(D-(1+\eps_n)(\delta+1/\nu))/D$ and $k_0\le(\gamma(2g-2)+g+D-1)/D$. The limit is $(2g-2)/(D-\delta)=1$. If $\sigma\le1+\eps'$, then also $\sigma/(1+\eps_n)\le1+\eps'$, and the first inequality gives the last one, because $\dd(P)$, $\dd(K)$, $\kappa_m$ and $\lambda_T$ are not negative. For the computation, increase $n$, $\nu$ and $\gamma$ until the right-hand side of \eqref{eq:sigma} is at most $1+\eps'$; the other data are computed by Theorem~\ref{thm:compute}.
\end{proof}

Here $h_\Omega$ is the height of the image of $P$ under the canonical map $(\omega_0:\dots:\omega_{g-1})\colon C\to\PP^{g-1}$, since $(1:x_1:\dots:x_{g-1})=(\omega_0:\dots:\omega_{g-1})$. So the last inequality of the corollary is Vojta's height inequality for the algebraic points of bounded degree on $C$ (\cite[p.~IV]{V87}; \cite[Conjecture~2.1]{V98} for a curve and the zero divisor), with the coefficient $1+\eps'$ and with its error term given as a function of the degree of the point. A recent preprint of Soul\'e states as a theorem an inequality of this shape for curves of genus two, with coefficient $12+\eps$ in place of $1+\eps'$ and a constant independent of the degree \cite[Theorem~A]{So26}.

\begin{remark}[from the announced Theorem~\ref{thm:announced}(A1)]\label{rem:ME}
Moret-Bailly's hypothesis $\mathrm{ME}(X,\mathcal M)$ for a height $h$ attached to a line bundle $\mathcal M$ on $X$ asks, for each $d$, for constants with $h(P)\le\frac1dA_{\mathrm{ME}}(X,h,d)\log\Delta_{K'}+B_{\mathrm{ME}}(X,h,d)$ for all $K'\supseteq K$ with $d_{K'}\le d$ and all $P\in X(K')$ \cite[(4.1.1)]{MB90}. Since $\dd(P)\le\dd(K')\le\frac1{d_K}\log\Delta_{K'}$ when $K(P)\subseteq K'$, and $\sA(r,n)$ and $\sE'(r,n)$ increase with $r$ while $1+\log d_K\ge1$, Corollary~\ref{cor:vojta} gives $\mathrm{ME}(C,\omega_C)$ with $A_{\mathrm{ME}}(C,h_\Omega,d)=(1+\eps')d/d_K$, the finitely many points of $\Sigma$ being absorbed in $B_{\mathrm{ME}}$. In the other direction, Moret-Bailly showed that $\mathrm{ME}$ for the single curve $y^2+y=x^5$ implies an $abc$ inequality over $\Q$ with a worse exponent \cite[Th\'eor\`eme~7.2]{MB90}.
\end{remark}

\subsection{Two examples}

\emph{The curve $y^2=x^5-1$.} Let $C$ be the curve of Section~\ref{sec:examples}.

\begin{corollary}[from the announced Theorem~\ref{thm:announced}]\label{cor:J}
Let $L$ be a number field and $(x,y)\in C(L)$ a point other than $\infty$. For every integer $n\ge4$,
\[
h(x)\le\frac{n+2}{n-3}\,\dd(L)+\frac{n+1}{n-3}\,\sA(d_L,n)+\frac{n+2}{n-3}\cdot\tfrac12\log2 ;
\]
in particular
\begin{align}
h(x)&\le6\,\dd(L)+5\,\sA(d_L,4)+3,&&\sA(d_L,4)=2^{2^{((d_L+3)!)^{160}\cdot36}},\label{eq:J3}\\
h(x)&\le5\cdot2^{49152}\,\dd(L)+5\cdot2^{2^{393216}}(1+\log d_L)^{2^{49152}}+3,\label{eq:J4}\\
h(x)&\le5\cdot2^{2^{138}}\log2+3&&\text{if }L=\Q.\label{eq:J5}
\end{align}
\end{corollary}

\begin{proof}
By \eqref{eq:J2} with $\eps=\eps_n$, for which $1-4\eps_n=\frac{n-3}{n+1}$, we have $h(x)\le\frac{n+1}{n-3}\fA+\frac{n+2}{n-3}\cdot\frac12\log2$ whenever $\abc{L}{\eps_n}{\fA}$ holds. The first inequality is the case of (A1) with $k=\Q$. For $n=4$ the last term is $3\log2<3$, and \eqref{eq:J3}, \eqref{eq:J4}, \eqref{eq:J5} are the cases of (A1) with $k=\Q$, of (A2), and of Lemma~\ref{lem:Q}; here $\sE(4)=2^{49152}$, $\sT(4)=2^{2^{393216}}$ and $\log\sK(4)=2^{2^{138}}\log2$.
\end{proof}

The canonical class of $C$ is that of $2\cdot\infty$, the divisor of poles of $x$; so $h\circ x$ is a height for the canonical class, and the first inequality of the corollary, applied with $L=\Q(P)$, is Vojta's inequality on this curve with the coefficient $\frac{n+2}{n-3}$, which tends to $1$.

\emph{Twisted Fermat curves.} The classical count that gives Proposition~\ref{prop:J}(b) applies to the curves $\alpha x^q+\beta y^q=1$ over any number field.
For $\alpha\in K^\times$ put $\rho_K(\alpha)=\frac1{d_K}\sum\log N\fp$, the sum over the primes $\fp$ of $K$ with $v_\fp(\alpha)\ne0$; by \ref{H2}, $\rho_K(\alpha)\le2h(\alpha)$.

\begin{proposition}\label{prop:K}
Let $\alpha,\beta\in K^\times$, let $q\ge1$ be an integer, $L/K$ a finite extension, and $(x,y)\in L^2$ with $\alpha x^q+\beta y^q=1$ and $xy\ne0$. Then
\begin{equation}\label{eq:K1}
r_L(\alpha x^q)\;\le\;\frac{3\,h(\alpha x^q)+\log2}{q}+\rho_K(\alpha)+\rho_K(\beta).
\end{equation}
If $\abc{L}{\eps}{\fA}$ holds and $q>3(1+\eps)$, put $\fB=\fA+(1+\eps)\bigl(\frac{\log2}q+\rho_K(\alpha)+\rho_K(\beta)\bigr)$; then
\begin{equation}\label{eq:K2}
h(\alpha x^q)\le\frac{q\,\fB}{q-3(1+\eps)},\qquad h(x)\le\frac{\fB}{q-3(1+\eps)}+\frac{h(\alpha)}q,\qquad h(y)\le\frac{\fB}{q-3(1+\eps)}+\frac{h(\beta)+\log2}q .
\end{equation}
\end{proposition}

\begin{proof}
Let $t=\alpha x^q$, so $1-t=\beta y^q$ and $t\notin\{0,1\}$. As in the proof of Theorem~\ref{thm:radical}, the primes of $L$ above the primes of $K$ at which $\alpha$ or $\beta$ is not a unit contribute at most $\rho_K(\alpha)+\rho_K(\beta)$ to $r_L(t)$. Let $\fP$ be another prime counted in $r_L(t)$, and $v=v_\fP$. Then $v(t)=q\,v(x)$ and $v(1-t)=q\,v(y)$. So $v(t)\ge q$, or $v(1/t)\ge q$, or $v(t)=0$ and $v(1-t)\ge q$ (a negative $v(1-t)$ would force $v(t)<0$). By \ref{H2}, applied to $t$, $1/t$ and $1-t$, and \ref{H1}, these three kinds of primes contribute at most $\frac1qh(t)$, $\frac1qh(t)$ and $\frac1q(h(t)+\log2)$. This proves \eqref{eq:K1}. Inserting it in $h(t)\le(1+\eps)r_L(t)+\fA$ gives the first inequality of \eqref{eq:K2}; the others follow from $q\,h(x)=h(t/\alpha)\le h(t)+h(\alpha)$ and $q\,h(y)=h((1-t)/\beta)\le h(t)+\log2+h(\beta)$.
\end{proof}

The count of radical against height in this proof is that of the classical deduction of Fermat's theorem for large exponents, which Oesterl\'e draws from Szpiro's conjecture through the inequality $|abc|\le\alpha'(\rad abc)^{\beta'}$ \cite[Proposition~1 and Corollaire, pp.~167--168]{Oe88} and Elkies from $abc$ \cite[(5)--(7), p.~101]{E91}; Darmon and Granville apply it to generalized Fermat equations and remark that it extends to such equations with coefficients whose prime divisors lie in a fixed finite set \cite[\S5.2, pp.~532--533]{DG95}, which is the role of the terms $\rho_K(\alpha)+\rho_K(\beta)$ here. The function $\alpha x^q$ has degree $q^2$ on the curve and takes the values $0,1,\infty$ at $3q$ points, so that $3/q$ is the ratio $\delta/D$.

\begin{corollary}[from the announced Theorem~\ref{thm:announced}]\label{cor:K}
Let $\alpha,\beta\in K^\times$, let $L\supseteq K$ be a number field with $[L:K]=r$, and $(x,y)\in L^2$ with $\alpha x^q+\beta y^q=1$ and $xy\ne0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $q\ge7$: $\displaystyle\max(h(x),h(y))\le\frac{2\,\dd(L)+\sA(r,0)\bigl(\dd(K)+(1+\log d_K)^{\sE'(r,0)}\bigr)+5h(\alpha)+5h(\beta)+1}{q-6}$.
\item If $q\ge7$ and $K=L=\Q$: $\displaystyle\max(h(x),h(y))\le\frac{2^{2^{90}}\log2+5h(\alpha)+5h(\beta)+1}{q-6}$.
\item If $q\ge10$: $\displaystyle\max(h(x),h(y))\le\frac{3\,\dd(L)+2^{2^{10368}}(1+\log d_L)^{2^{60}}+7h(\alpha)+7h(\beta)+1}{q-9}$.
\end{enumerate}
\end{corollary}

\begin{proof}
For (i) and (ii) use \eqref{eq:K2} with $\eps=1$ and $\fA$ from (A1) for $n=0$, respectively from Lemma~\ref{lem:Q} for $n=0$; for (iii) use $\eps=2$ and (A3) for $n=0$, where $\sS(0)=2^{4096^{864}}=2^{2^{10368}}$. In each case bound $\rho_K$ by twice the height, $\frac1q$ by $\frac1{q-3(1+\eps)}$, and the terms with $\log2$ by $1$: they are at most $\frac27\log2+\log2$ in (i), (ii) and $\frac3{10}\log2+\log2$ in (iii).
\end{proof}

From the announced Theorem~\ref{thm:announced}(A4) we also get a statement about the Fermat curves themselves. For $\alpha=\beta=1$ and $K=L=\Q$, the first inequality of \eqref{eq:K2} with $\eps=1$ and Lemma~\ref{lem:Q} for $n=0$ give $(q-6)h(x)\le2^{2^{90}}\log2+\frac2q\log2$; since $h(x)\ge\log2$ at a point with $xy\ne0$, there is no such point when $q\ge2^{2^{90}}+7$. A bound of this kind, $q\le3\cdot2^{2^{90}}+6$, was derived from (A4) by Jos\'e Hdz.\ Stgo.\ in an answer to a MathOverflow question of David White \cite{MO}; the theorem of Wiles is of course far stronger, and the computation only serves as a comparison.

\begin{remark}[the direct statements of the announcement]\label{rem:compare}
The announcement \cite{A} also bounds the heights of the points of plane curves of genus at least two directly, in terms of the degree and the height of an equation (files \path{EffectiveMordell.lean}, \path{MordellPlaneCurves.lean} and \path{EffectiveMordellSharp.lean}), and it contains a form of Vojta's conjecture with truncated counting function for points of bounded degree (\path{VojtaConjecture.lean}), which for a curve of genus at least two and the zero divisor has the shape of Corollary~\ref{cor:vojta}. We use none of these statements. The direct height bounds are uniform in the curve, which ours are not. For curves and fields of moderate size, those with the smallest constants are far smaller than ours: for $y^2=x^5-1$ over $\Q$ the bounds of the declarations \path{Arithmetic.CurveHeights.Plane} and \path{Arithmetic.CurveHeights.Superelliptic} are below $2^{2^{58}}$, where \eqref{eq:J5} is about $2^{2^{138}}$ (the bound of the declaration \path{Arithmetic.IntegralPoints.AllDegrees.Mordell} is about $2^{2^{421}}$). Their coefficients of the discriminant term are large, where \eqref{eq:J3} has the coefficient $6$ and Corollary~\ref{cor:vojta} the coefficient $1+\eps'$. What the present paper adds is Theorems~\ref{thm:A} and~\ref{thm:B}, which do not depend on the announcement, and the derivation of such bounds from the $abc$ inequalities alone.
\end{remark}

\section{How this paper was produced and checked}\label{sec:prov}

This paper was written by Claude Fable 5.2 at effort max (Anthropic), an AI model. It replaces an unposted draft by GPT-6 Astra (OpenAI), ChatGPT Pro mode, which had the same aim. From that draft come: the idea of Lemma~\ref{lem:A}, namely to compare heights with a bounded, computable error through integrality over $K[f]$ and degree bounds for the coefficients of characteristic polynomials, with one root estimate for all functions at once (there with poles on $f^*(\infty)$ and for points of $C(K)$); the device of Proposition~\ref{prop:G}, to pass to the height in a projective embedding by multiplying monomials in the coordinates with functions from a Riemann--Roch space (there with a fixed ratio); the bookkeeping of Belyi's algorithm in Section~\ref{ssec:belyialg}, with one maintained set normalized once into $[0,1]$ (the polynomial form and the counts that prove termination are Belyi's and van Frankenhuysen's, see the paragraph after Proposition~\ref{prop:belyi}); the search for a function outside finitely many proper subspaces by enumeration, used in the proof of Theorem~\ref{thm:compute}(2); the passage from (A4) to Lemma~\ref{lem:Q}; the use, in Corollary~\ref{cor:list}, of the classical enumeration by coefficient bounds; and a qualitative comparison with the direct bound of \path{EffectiveMordell.lean}, which Remark~\ref{rem:compare} extends. New in this version are: the single function $m$ with poles on $f^*(-1)$ and the certificate of Definition~\ref{def:datum}, with the proof of Lemma~\ref{lem:local} (the draft used one function for each component of the three fibres, as in \cite{vF99}, and its radical inequality relied on reduction properties of models that were listed but not proved); the passage to all finite extensions $L/K$ with a constant independent of $L$; the condition $(1+\eps)j<N$ with $j/N$ arbitrarily close to $\delta/D$, where the draft had the fixed ratio $(\delta+1)/D$; the computation of a certificate (Theorem~\ref{thm:compute}(2)); the example of Section~\ref{sec:examples}; in Section~\ref{sec:announced}, the use of the relative, slope-one and slope-two forms of the announced inequalities, Corollary~\ref{cor:vojta} and the examples; and the account of earlier work.

The checks were made in two stages. In the first, the complete text of an earlier arrangement of the paper, in which the consequences of the announced inequalities stood beside the main results, was checked by Claude Opus 5.5 at effort max, which did not write the paper.

\emph{Proofs.} Every theorem, proposition, corollary, lemma and remark was re-derived line by line from the text. An audit of a preliminary version had found a wrong bound for a discriminant, a wrong sentence in a comparison of bounds, a bound in Proposition~\ref{prop:K} that was asserted without derivation, and missing steps in the proof of Theorem~\ref{thm:compute}(2). The audit of the complete text found no error in a proof; it found a claim of computability that Theorem~\ref{thm:compute} did not cover, three remarks whose use of the announced inequalities was not marked, and two wrong summary sentences in a comparison of bounds. After these were corrected, the changed paragraphs were audited again; this found two inaccurate sentences, one in the introduction, about which theorem gives the constant of Example~\ref{ex:intro}, and one in the present section, and it led to changes of wording and notation. The checks of the preliminary version also proposed the form of inequality~\eqref{eq:K1} with the terms $\rho_K$ and the remark that the functions $\pi_i$ of a datum need no integrality condition; and the second audit observed, as did the writer, that equality holds in~\eqref{eq:J1}.

\emph{Computations.} The identities, divisors and constants of Proposition~\ref{prop:J} were verified exactly by computer algebra. The inequalities of Proposition~\ref{prop:J}(a) and~(b) and Lemma~\ref{lem:local} were tested at $7240$ rational and $1452$ quadratic values of $x$ on $y^2=x^5-1$, Lemma~\ref{lem:A} at $1956$ rational values, and~\eqref{eq:K1} at $24000$ random rational instances and at $4404$ points over quadratic fields. Controls in which a weakened hypothesis or a sharpened constant must fail did fail, among them those of Remarks~\ref{rem:local}(2) and~\ref{rem:J}(1). The algorithm of Proposition~\ref{prop:belyi} was run on the set of Remark~\ref{rem:belyideg}, and the sizes quoted in Remark~\ref{rem:compare} were recomputed. The recomputation found values of $r_L(x_0^5)-4h(x_0)$ that approach $\frac12\log2$, which led the writer to part~(b) of Proposition~\ref{prop:J}.

\emph{Sources.} Each citation of a work that could be opened was compared with the source at the place cited, the restatements of the announced statements with the Lean files and with the definitions of Mathlib that they use (after an earlier comparison by Claude Opus 5.5 at effort high), and the bibliography with bibliographic databases. Five sentences about sources, two restatements and three bibliography entries were corrected, and credits that were missing at their place of use were added.

In the second stage the writer rearranged the paper into its present form: the consequences of the announced inequalities were collected in Section~\ref{sec:announced} and shortened, and the introduction was rewritten. A comparison by script of every statement and proof with the audited text shows the following. The statements and proofs of Theorems~\ref{thm:A} and~\ref{thm:B} and of Sections~\ref{sec:conv} to~\ref{sec:examples} are those that had been audited, with the corrections named above. What changed in them is: the notation (the integer $\gamma$ of Proposition~\ref{prop:G} and Theorem~\ref{thm:compute} was called $c$, and the coefficients in Theorem~\ref{thm:A} and Definition~\ref{def:datum} are now written out) and some cross-references; the division of Theorem~\ref{thm:compute} into its present parts; the statement of equality in Proposition~\ref{prop:J}(b), with its proof; and the remarks that follow that proposition, from which two items were removed and in which one was reworded. The statements and proofs of Section~\ref{sec:announced} are also the audited ones, with these changes: Corollary~\ref{cor:list} was a part of Theorem~\ref{thm:compute}; the last assertion of Corollary~\ref{cor:vojta}, with the sentence on its computation, was a separate theorem of the introduction, proved in the same way, and the integer $\gamma$ and the number $\eps'$ of that corollary were called $c$ and $\eps_0$; Lemma~\ref{lem:Q} was stated as an implication with (A4) as its hypothesis; one sentence of Remark~\ref{rem:lean} was shortened, and the last sentence of Remark~\ref{rem:ME} stood in the account of earlier work; two remarks on the examples and one on the sizes of the constants were removed; and Remark~\ref{rem:compare} replaces a longer comparison. Example~\ref{ex:intro} and the text between the statements were written or rewritten in this stage. For the present text the writer recomputed with scripts the constants, identities and sizes stated in Sections~\ref{sec:belyi} to~\ref{sec:announced}, and tested~\eqref{eq:J1} again at $4573$ rational values of $x$, the point of equality among them, and~\eqref{eq:K1} at $3000$ random rational instances. Claude Sonnet 5.5 at effort high, which did not write the paper, then compared with the sources, at the places cited, the citations that are new or were changed after the first stage and those on which a statement or a proof relies; it compared the restatements of the announced statements with the Lean files again, verified the bibliography entries that had changed, checked the $33$ rows of the table of credits kept with the paper that were new or had changed, and compared the abstract and the introduction with the statements of the body. It found no difference from the Lean files and no error in the bibliography. It found a phrase in quotation marks that was not the source's wording, a missing citation, six sentences of the abstract and the introduction that were less precise than the statements they summarize, two places in Section~\ref{sec:announced} where the use of the announced inequalities was not marked, and five incomplete or inaccurate sentences in the present section, and it corrected five rows of the table of credits. The writer made these corrections; they, and the proofs in the present arrangement, have not been checked again by a second model.

The works \cite{Fa83}, \cite{vF02}, \cite{He02}, \cite{Kh02} and \cite{Fu16}, the chapters of \cite{V87} and the body of \cite{BG06} were not opened. They are cited through the accounts named in the text: \cite{Fa83} for the fact that it proves Mordell's conjecture, as stated by Elkies \cite[p.~100]{E91}, \cite{He02} for the existence of the algorithm only, \cite{Fu16} as quoted in \cite{Ba04}, and \cite{BG06} at a section located through its table of contents and index. No human has verified the proofs, and nothing in this paper has been formally verified.

\end{document}